\documentclass{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\title[Tate--Shafarevich groups in common quadratic twists]{Two-primary direct summands of Tate--Shafarevich groups in common quadratic twists}
\author{Haoyang Yuan}

\email{zgqyhy@163.com}
\begin{document}
\begin{abstract}
Let $A_1,\ldots,A_s$ be positive-dimensional abelian varieties over a number field $K$ and $H_1,\ldots,H_s$ finite abelian $2$-groups. For each fixed $N\ge1$, the common quadratic twists $d$ for which $H_i^{\oplus N}$ is a direct summand of $\operatorname{Sha}(A_i^d/K)$ for every $i$ have lower density at least $e^{-CN^2}$ for some $C>0$ independent of $N$. Twists are ordered by the norm of the relative discriminant, with arbitrary local square classes prescribed at finitely many places. The same estimate holds when all $2$-primary Selmer coranks are restricted to be at most a constant $C'$ independent of $N$. Either the resulting lower densities are uniformly positive in $N$, or the upper densities are $O(e^{-cN^2})$ for some $c>0$ even without the corank restriction.
\end{abstract}
\maketitle

\section{Introduction}
For an abelian variety over a number field, Bhargava, Klagsbrun, Lemke Oliver and Shnidman \cite[Conjecture 1.1]{BK} ask whether a positive proportion of its quadratic twists have an element of a given order in their Tate--Shafarevich group. We prove the conjecture for every power of two.

Flynn \cite[Theorem 1]{Flynn} constructed, in each positive dimension, an absolutely simple Jacobian over $\mathbf{Q}$ whose quadratic twists have arbitrarily large $\operatorname{Sha}[2]$. We prescribe finite abelian two-groups as direct summands of $\operatorname{Sha}$ for several abelian varieties at once and give a lower density bound for the common twists.

Write $A^d$ for the quadratic twist of $A/K$ by the square class $d\in K^\times/K^{\times2}$. Following \cite[\S1]{height}, we order twists by the height
\[
 H(d)=\prod_{v_{\mathfrak p}(d)\ {\mathrm{odd}}}\mathrm{N}\mathfrak p .
\]
Prescribe local square classes at a finite set of places. Let $\Pr_X$ be the uniform probability measure on the square classes $d$ satisfying these conditions and $H(d)\le X$.

\begin{theorem}\label{main}
Let $A_1,\ldots,A_s$ be positive-dimensional abelian varieties over a number field $K$ and $H_i$ finite abelian two-groups. There exist $C,C'>0$ such that for every fixed integer $N\ge1$,
\[
 \liminf_{X\to\infty}\Pr_X\left(
 \begin{array}{l}
 H_i^{\oplus N}\text{ is a direct summand of }\operatorname{Sha}(A_i^d/K),\\
 \operatorname{corank}_{\mathbf{Z}_2}\operatorname{Sel}_{2^\infty}(A_i^d/K)\le C'
 \end{array}
 \ \text{for all }i\right)\ge e^{-CN^2}.
\]
The assertion also holds with the norm of the relative discriminant as height.
\end{theorem}
The direct summands are taken in the category of abelian groups. The constants $C,C'$ depend only on the varieties, the groups $H_i$ and the prescribed local classes.

A cyclic factor of order $2^j$ contributes one dimension to the drop from level $j$ to level $j+1$ in the images of descent to level one. Section~\ref{lattices} estimates this drop from Frobenius fixed dimensions, with an error having a Gaussian tail. When the main term vanishes, the required multiplicity follows from a rank bound for a finite Cassels--Tate pairing or an inertia bound for an isogeny Selmer group.

Smith combined bilinear estimates for residue symbols \cite{SmithI} with Chebotarev estimates \cite{Smith}. We prove the prime sum estimates for the first descent in Sections~2 and~\ref{first}. Extending the cochain calculation of \cite[\S4]{NC} to isogeny kernels with unequal elementary divisors allows us to vary all the pairings by a single alternating matrix in \S\ref{transfer}.

\section{A prime sum estimate}
Write $\mathrm{N}$ for the absolute ideal norm over a fixed number field $F$, and $G_F$ for its absolute Galois group.
\begin{lemma}\label{zero}
Fix $d_0$ and $\epsilon>0$. Among nontrivial irreducible complex representations of $G_F$ with finite nilpotent image of order at most $d_0$ and kernel field of absolute discriminant at most $U$, all but $O(U^\epsilon)$ isomorphism classes satisfy, simultaneously for $Z\ge(\log(3U))^{C_0}$ and $1<\lambda\le2$,
\[
 \left|\sum_{Z<\mathrm{N}\mathfrak{p}\le\lambda Z} \operatorname{Tr}\rho(\mathrm{Fr}_{\mathfrak{p}})\right| \ll (Z/\log Z)\exp(-c\sqrt{\log Z}).
\]
Ramified primes are omitted. The constants depend only on the fixed data.
\end{lemma}
\begin{proof}
We may assume $0<\epsilon<1$. We first prove by induction on the group order that every irreducible complex representation of a finite nilpotent group is monomial. Factoring out the kernel reduces the proof to faithful representations, and the assertion holds for abelian groups. In the nonabelian case choose a noncentral element whose image is central modulo the center. Together with the center it generates an abelian normal subgroup. This subgroup cannot act by scalars since the representation is faithful. Its weight spaces form a single orbit by irreducibility. The representation is therefore induced from the action of a proper stabilizer on one weight space. That action is irreducible, so induction applies.

It follows that the Artin $L$-function of each nontrivial irreducible representation in the lemma is a nonprincipal Hecke $L$-function. For nonisomorphic $\rho_i,\rho_j$ the representation $\rho_i\otimes\bar\rho_j$ also has nilpotent image and no trivial constituent. The corresponding $L$-functions are therefore entire. Their conductors including the field factor are at most $U^{2d_0}$ by the regular conductor-discriminant formula and $V^H\otimes W^H\subset(V\otimes W)^H$ for each ramification group. The Hecke functional equation, Stirling and Phragm\'en--Lindel\"of between $-1/2$ and $4$ give, with $A\ge2$ fixed,
\[
 |L(\sigma+it)|\ll U^A(2+|t|)^A\qquad(3/4\le\sigma\le4).
\]

For sufficiently large $U$, consider any $J=\lceil U^\epsilon\rceil$ pairwise nonisomorphic representations in the family. Set $\kappa=1/\log U$, $B=8(A+2)$, $Z_0=U^B$ and $\alpha=1+1/\log Z_0$. Write $L_i(s)=L(s,\rho_i)$ and let $u_i(\mathfrak{a})$ be the Dirichlet coefficients of $1/L_i(s)$. For any finitely supported sequence $b_{\mathfrak{a}}$ we have
\begin{equation}\label{large}
 \sum_{i\le J}\left|\sum_{\mathfrak{a}}b_{\mathfrak{a}}u_i(\mathfrak{a})\right|^2 \ll(\log U)^{O(1)}\sum_{\mathfrak{a}} (Z_0+\mathrm{N}\mathfrak{a})^\alpha |b_{\mathfrak{a}}|^2 .
\end{equation}
To prove \eqref{large}, consider the Gram matrix of the rows $u_i(\mathfrak{a})(Z_0+\mathrm{N}\mathfrak{a})^{-\alpha/2}$. The local determinant polynomials bound its diagonal entries by $\zeta_F(\alpha)^{O(1)}$. For $i\ne j$ factor the series of coefficient products as
\[
 \sum_{\mathfrak{a}} \frac{u_i(\mathfrak{a})\overline{u_j(\mathfrak{a})}}{(\mathrm{N}\mathfrak{a})^s} = L(s,\rho_i\otimes\bar\rho_j)H_{ij}(s).
\]
At an unramified prime the series on the left and the tensor product $L$-function have the same linear coefficient, $\operatorname{Tr}\rho_i(\mathrm{Fr}_{\mathfrak{p}}) \overline{\operatorname{Tr}\rho_j(\mathrm{Fr}_{\mathfrak{p}})}$. For $\Re s\ge3/4$ the local factor of $H_{ij}$ is therefore $1+O((\mathrm{N}\mathfrak{p})^{-3/2})$ at such primes and $1+O((\mathrm{N}\mathfrak{p})^{-3/4})$ at the $O(\log U)$ remaining primes. Ordering the latter by norm gives $H_{ij}(s)\ll\exp(O((\log U)^{1/4}))$.

Apply Mellin inversion with kernel $Z_0^{s-\alpha}\Gamma(s)\Gamma(\alpha-s)/\Gamma(\alpha)$ to this series. Shift the line from $1<\Re s<\alpha$ to $\Re s=3/4$. The growth bound for the tensor product and the exponential decay of the gamma factors give $O(Z_0^{-1/4}U^{A+o(1)})$ for each off-diagonal entry. Since $JZ_0^{-1/4}U^{A+o(1)}=o(1)$, the absolute row sums are $(\log U)^{O(1)}$, proving \eqref{large}.

Let $M_i$ be the Dirichlet polynomial obtained by truncating $1/L_i$ at norm $Z_0$, and set $E_i=1-L_iM_i$. On $\sigma_+=1+\kappa$, $E_i(s)=L_i(s)\sum_{\mathrm{N}\mathfrak{a}>Z_0}u_i(\mathfrak{a})(\mathrm{N}\mathfrak{a})^{-s}$. Here $|L_i(s)|\le\zeta_F(\sigma_+)^{d_0}$ and the weighted square sum for the tail in \eqref{large} is $\ll\zeta_F(2\sigma_+-\alpha)\ll\log U$. On $\sigma_-=3/4$ the corresponding sum for $M_i$ is $\ll Z_0^\alpha\zeta_F(3/2)\ll Z_0$. Applying \eqref{large} and the bound on $L_i$ gives
\[
 \sum_i|E_i(\sigma_++it)|^2\ll U^{o(1)},\qquad \sum_i|E_i(\sigma_-+it)|^2\ll U^{B+2A+o(1)}(2+|t|)^{2A}.
\]
Put
\[
 \tau=\epsilon/8,\quad T=U^\tau,\quad P=B+2A+2A\tau, \quad\delta=\epsilon/(32P),\quad \widetilde E_i(s)=e^{(s-1)^2/T^2}E_i(s).
\]
Suppose each $L_i$ has a zero in $\Re s\ge1-\delta$, $|\Im s|\le T$. Let $D_i$ be the disk of radius $\kappa/2$ about one such zero and set $D=\bigcup_iD_i$. Apply the three-lines theorem to the scalar product of $(\widetilde E_i)_i$ with an arbitrary unit vector. The left interpolation weight on $D$ is at most $4\delta+6\kappa$, so $\sum_i|\widetilde E_i|^2\le U^{4\delta P+o(1)}$ there.

At the center of $D_i$ we have $E_i=1$ and the exponential weight is bounded below in modulus. The mean value inequality and $\operatorname{area}(D)=O(T)$ give
\[
 J\kappa^2\ll\sum_i\int_{D_i}|\widetilde E_i|^2\,dA \le\int_D\sum_i|\widetilde E_i|^2\,dA\ll T U^{4\delta P+o(1)}.
\]
This contradicts $J\ge U^\epsilon$ since $\tau+4\delta P=\epsilon/4$. As the $J$ representations were arbitrary, fewer than $J$ isomorphism classes have a zero in the rectangle.

For the remaining representations put $R=\log(3U)$, $x=\log Z$, $H=R^8e^{\sqrt x}$. If $H+3\le U^\tau$ we use the zero-free rectangle just proved. Otherwise $R\ll_\tau1+\sqrt x$ and the rectangle can be continued up to $H+3$ with width $\delta_1=\min(\delta,c_1/(R+\log(6+H)))$. For $|t|\ge1$ the logarithmic derivative of the zeta function of the kernel field gives
\[
 -\Re(\zeta'/\zeta)(\sigma+it)\le \Re(\sigma+it-1)^{-1}+O(\log(U(3+|t|))) -\sum_\rho\Re(\sigma+it-\rho)^{-1}
\]
for $1<\sigma\le2$, also with the pole retained at zero height. This follows from the completed product and Stirling. Apply weights $3,4,1$ at $0,\gamma,2\gamma$ to a zero $\beta+i\gamma$ with $|\gamma|\ge1$. Positivity of $3+4\cos u+\cos 2u$ gives $4/(\sigma-\beta)\le3/(\sigma-1)+O(\log(U(3+|\gamma|)))$. Taking $\sigma-1$ a sufficiently small multiple of the reciprocal logarithm proves the claim by Artin factorization and entireness.

With width $w=\delta$ or $\delta_1$, Borel--Carath\'eodory on disks centered at $2+it$ of radius $1+3w/4$ applied to $\log L$ and Cauchy's estimate give $|L'/L|\ll(R+\log(6+H))w^{-2}$ through $\Re s=1-w/4$, $|t|\le H$. In Perron's formula for $-L'/L$ on the line $1+1/x$, truncation at height $H$ gives an error $O((1+Z/H)x^2)$ uniformly for endpoints in $[Z,2Z]$. The coefficient at integer norm $m$ is $O(\log m)$, and after the two nearest integers are removed the terms near the endpoint are bounded by a harmonic sum. The integrals on the shifted contour are
\[
 \ll(R+\log(6+H))w^{-2} (Z/H+Z^{1-w/4}\log(2H)).
\]
Prime powers of exponent at least two and ramified primes contribute $O((\sqrt Z+R)x^2)$. If $w=\delta$, then $R\le e^{x/C_0}$ and $H=R^8e^{\sqrt x}$, so $C_0>32/\delta$ makes the total error $\ll Z e^{-c\sqrt x}$. In the other case $R+\log(6+H)\ll_\tau 1+\sqrt x$ and $wx\gg\sqrt x$, giving the same bound. Partial summation removes the logarithmic weight.
\end{proof}

\section{The first descent}\label{first}
Fix a finite Galois extension $L/K$ containing the four-torsion fields of the varieties under consideration and $\mu_4$. Write $G=\operatorname{Gal}(L/K)$. Let $S$ contain the archimedean and dyadic places, the primes of bad reduction, the primes ramified in $L/K$, and the places with prescribed local data. Enlarge $S$ until the rings of $S$-integers in all intermediate fields have class number one. Write $\mathfrak{a}=\prod_{q\notin S,\ v_q(d)\ {\mathrm{odd}}}q$ and let $U=K(S,2)$ be the finite group of square classes with even valuations outside $S$. Put $W=\prod_{v\in S}K_v^\times/K_v^{\times2}$ and let $\operatorname{loc}$ denote localization at $S$.

Choose a generator outside $S$ of each ideal prime to $S$ and take its local square classes at $S$. Two generators differ by an $S$-unit, so the image in $W/\operatorname{loc}U$ is independent of the choice. The resulting map is surjective by weak approximation and factors through a ray class group. For fixed $w\in W$ write $H(d)=c(w)\mathrm{N}\mathfrak{a}$ when $\operatorname{loc}(d)=w$. The number of such $d$ with $H(d)\le X$ is asymptotic to
\[
 \frac{|\ker(\operatorname{loc}|_U)|}{|W/\operatorname{loc}U|c(w)} \frac{\operatorname{Res}_{s=1}\zeta_K(s)}{\zeta_K(2)} \prod_{\mathfrak{p}\in S_f}(1+(\mathrm{N}\mathfrak{p})^{-1})^{-1}X.
\]
Squarefree inclusion--exclusion in ray classes gives the count of admissible ideals $\mathfrak{a}$. Each such ideal has $|\ker(\operatorname{loc}|_U)|$ preimages with local data $w$. For discriminant height only the factor $c(w)$ changes. We therefore work with one $w$ at a time and sum over the finitely many allowed $w$ at the end.

For $A/K$ write $F_A=\sum_{q\mid\mathfrak{a}}\dim A[2]^{\mathrm{Fr}_q}$. For stable $D\subset A[2]$ let $f_D=F_{A/D}-F_A$ and $R_D=\max_{D'\subseteq D}f_{D'}$ over stable subspaces. For $x\in\operatorname{Sel}_2(A^d/K)$ let $v_i$ be its value on a generator of the maximal elementary abelian $2$-quotient of inertia at $q_i\mid \mathfrak{a}$. Define
\[
 D(x)=\langle\sigma v_i-\tau v_j:\sigma,\tau\in G,\ i,j\rangle, \qquad X_D=\{x\in\operatorname{Sel}_2(A^d/K):D(x)\subseteq D\}.
\]
We allow $i=j$, so $D(x)$ also contains the differences between conjugates of a single inertia value.

\begin{proposition}\label{tail}
Let $Y_D$ be any of the following dimensions over $\mathbf{F}_2$.
\begin{enumerate}
\item $\dim X_D$.
\item The dimension of the Selmer group of $A^d\to(A/D)^d$.
\item The dimension of the kernel of the induced map
\[
 \operatorname{Sel}_{2^\infty}(A^d/K) \longrightarrow \operatorname{Sel}_{2^\infty}((A/D)^d/K).
\]
\end{enumerate}
Then
\[
 Y_D\ge R_D-O(1),\qquad \limsup_{X\to\infty}\Pr_X(Y_D>R_D+a)\ll e^{-ca^2}\quad(a\ge0).
\]
Suppose we restrict to twists for which $R_D=0$ and every negative $f_{D'}$ with $D'\subseteq D$ is at most $-a_X$, where $a_X\to\infty$. With at most $o(X)$ exceptions, every $x\in X_D$ then satisfies $f_{D(x)}=0$.
\end{proposition}

\subsection{Equations and characters}
Fix an integer $g\ge1$ and put $B=A^g$, $M=B[2]$ and $n=\dim M$. We use the same definitions of $D(x)$ and $f_D$ for $B$. For each $q_i\mid\mathfrak{a}$ choose a prime $Q_i$ above it in $L$, $g_i=\mathrm{Fr}_{Q_i}$, $G_i=\langle g_i\rangle$, $J_i=L^{G_i}$. Choose $a_i$ generating $\mathfrak{p}_i=Q_i\cap J_i$ outside $S_{J_i}$. The prime $\mathfrak{p}_i$ has residue degree one over $q_i$ and extends to $Q_i$ in $L$. Write $d=d_0\prod_i N_{J_i/K}a_i$ with $d_0\in U$. For $a\in J_i^\times$ let $\chi_a$ be its quadratic character. Every $x\in H^1(K,M)$ unramified outside $S$ and the primes dividing $\mathfrak{a}$ has a unique expression
\[
 x=\phi_0+\sum_i\operatorname{cor}_{J_i/K}(\chi_{a_i}\otimes v_i),\qquad v_i\in M^{g_i},\quad \phi_0\in H^1_S(K,M).
\]
The $i$th corestriction has inertia value $v_i$ at $q_i$ and zero at all other primes outside $S$. Thus the inertia values of $x$ determine the $v_i$. Subtracting the indicated sum leaves an element of $H^1_S(K,M)$, the subgroup unramified outside $S$, which has order $2^{O(g)}$.

At $q_i$ inertia acts by sign on the twisted Tate module. Since the local group has an open pro-odd subgroup of finite index,
\[
 M^{g_i}=B^d(K_{q_i})[2^\infty]\xrightarrow{\ \sim\ } B^d(K_{q_i})/2B^d(K_{q_i}).
\]
The Kummer cocycle of $v_i$ is the twisted coboundary of any half $\tilde v_i$. Its inertia value is $v_i$, and changing the half changes its Frobenius value by an element of $(g_i-1)M$. With $p_i\colon M\to M_{g_i}$ the coinvariant projection and $\rho_4$ the action on $B[4]$, the local equation is
\[
 p_i x(\mathrm{Fr}_i)=U_i(v_i)+\chi_d(\mathrm{Fr}_i)p_i v_i,\qquad U_i(v)=p_i((\rho_4(\mathrm{Fr}_i)-1)\tilde v),\quad 2\tilde v=v .
\]
Fix the Frobenius lifts in these equations. For $D=D(x)$ all conjugates of the inertia values have a common image $\bar a\in(M/D)^G$. Modulo $D$ the $j$th corestriction is $\chi_{N_{J_j/K}a_j}\otimes\bar a$ by the projection formula. Their sum cancels the corresponding part of the twist character. Thus
\[
 U_i(v_i)=\phi_0(\mathrm{Fr}_i)+\chi_{d_0}(\mathrm{Fr}_i)\bar a \quad\bmod D+(g_i-1)M .
\]
The number of possible $v_i$ above $\bar a$ is either zero or
\[
 b_i=\frac{|(B/D)[2]^{g_i}|}{|(M/D)^{g_i}|}.
\]
Two solutions differ by an element of $D^{g_i}$. For $v\in D^{g_i}$ the class of $\tilde v$ modulo $D$ lifts $v$ in
\[
 0\longrightarrow M/D\longrightarrow (B/D)[2] \xrightarrow{\,2\,}D\longrightarrow0.
\]
The connecting map $D^{g_i}\to(M/D)_{g_i}$ therefore sends $v$ to the image of $U_i(v)$. Each nonempty fiber is a coset of the kernel, of order $b_i$ by exactness.

For $i\ne j$ and a double coset $G_i\sigma G_j$ put
\[
 J_{ij,\sigma}=L^{G_i\cap\sigma G_j\sigma^{-1}},\quad b_{ij,\sigma}=N_{J_{ij,\sigma}/J_i}(\sigma a_j),\quad x_{ij,\sigma}=[b_{ij,\sigma}/\mathfrak{p}_i],
\]
where $[\,\cdot\,/\mathfrak{p}_i]$ is the additive quadratic residue symbol. The double coset contributes $x_{ij,\sigma}p_i\sigma v_j$ to the left side of the local equation and $x_{ij,\sigma}$ to $\chi_d(\mathrm{Fr}_i)$. In the corestriction formula the factors telescope along the Frobenius orbit of $\sigma G_j$ on $G/G_j$. The remaining sign records the action on a square root of the product over this orbit. Reciprocity over $J_{ij,\sigma}$ gives
\[
 x_{ij,\sigma}+x_{ji,\sigma^{-1}} =\sum_{w\in S_{J_{ij,\sigma}}}(a_i,\sigma a_j)_w .
\]
Different double cosets give distinct primes over $q_j$ in $J_i$, each with valuation one in its own norm. Expanding the row equations by the characters $r_i\in(M^*)^{g_i}$, with denominator $\prod_i|M^{g_i}|$, gives coefficient
\begin{equation}\label{edge}
 (r_i+\sigma r_j)(v_i+\sigma v_j)
\end{equation}
on the single remaining edge sign. Here $M^*$ denotes the linear dual. The pure terms come from the two twist characters. All other signs are single-prime functions or depend on fixed local square classes.

Fix a sufficiently deep $G$-stable ray modulus supported on $S_L$. Let $\mathcal{P}$ be the set of primes of $K$ outside $S$ that split completely in $L$ and whose primes above them are principal in this ray class group. For $q_i\in\mathcal{P}$ take $a_i$ to be a ray generator of $Q_i$. Choose the modulus so that every quadratic character unramified outside $S_L$ factors through the ray class group. We also require $a_i$ to be locally square at $S_L$ and half its trace to each subfield of index two in $L$ to be locally square at all places above $S$. For an involution $\sigma\in G$,
\begin{equation}\label{self}
 [\sigma a_i/Q_i]=0 .
\end{equation}
To prove \eqref{self}, put $J=L^{\langle\sigma\rangle}$, $L=J(\sqrt\theta)$, $b=a_i+\sigma a_i$, $u=a_i\sigma a_i$, $\mathfrak{p}=Q_i\cap J$. The ray makes $b/2,u$ squares at $S_J$. By reciprocity $[\sigma a_i/Q_i]=[b/\mathfrak{p}]$ is the sum of $v_{\mathfrak{r}}(b)[u/\mathfrak{r}]$ off $S_J$. At each contributing prime the residue of $a_i$ is a trace-zero unit in the quadratic algebra, so its norm has class $-\theta$. Thus the sum is $\sum_{w\in S_J}(-\theta,2)_w=0$ by reciprocity, since $L/J$ is unramified outside $S_J$. If
\begin{equation}\label{selfzero}
 (r_i+\sigma r_i)(v_i+\sigma v_i)=0\quad(\sigma\in G),
\end{equation}
the terms involving only $q_i$ cancel in the character exponent. Indeed, inverse pairs cancel by reciprocity, involutions contribute zero by \eqref{self}, and $\phi_0,\chi_{d_0},U_i$ vanish at $q_i$. Including the twist term, the contribution of $q_i$ to its own row is the action of
\[
 \Theta_i=\sum_{\sigma\ne1}[\sigma a_i/Q_i](1+\sigma)\in\mathbf{F}_2[G].
\]
The identity term in the corestriction cancels the ramified part of the twist sign. Reciprocity gives $\Theta_i^*=\Theta_i$, where $*$ denotes inversion of group elements, and the augmentation of $\Theta_i$ is zero.

\subsection{Two cancellation estimates}
Let the two prime variables range over distinct primes in dyadic intervals of norms $Y$ and $Z$, where $Y\le Z$. For fixed Frobenius and local square classes, the sum of any nonempty product of distinct signs $(-1)^{x_{ij,\sigma}}$, weighted by a product of two functions of modulus at most one, one in each prime, is
\begin{equation}\label{bil}
 \ll\frac{YZ}{\log Y\log Z}\exp(-c\sqrt{\log Y}).
\end{equation}
Use reciprocity to put the large variable in the denominator. Apply Cauchy--Schwarz in the larger variable to remove its weight and extend the outer sum to all primes of its intermediate field. In the resulting second moment there are $O(Y/\log Y)$ pairs of smaller primes lying over the same prime of $K$.

For pairs over distinct primes of $K$, the product character ramifies outside $S$ above precisely those two primes, since the valuations attached to distinct double cosets have disjoint support. Its discriminant is at most $Y^C$ for a fixed $C$, and its ramification determines the pair up to bounded multiplicity. Lemma~\ref{zero} with $\epsilon<1/(2C)$ leaves $O(Y^{1/2})$ exceptional pairs. The threshold on $Z$ holds for large $Y$ since $Z\ge Y$. Writing $y=Y/\log Y$, $z=Z/\log Z$ and $\mathcal{B}$ for the original sum, we obtain
\[
 |\mathcal{B}|^2\ll z^2\bigl(y+Y^{1/2}+y^2 e^{-c\sqrt{\log Z}}\bigr).
\]
The three terms correspond to pairs over the same prime, exceptional pairs and the remaining pairs. Taking square roots gives \eqref{bil}.

Put $t=\log\log X$ and $Y_0=\exp(t^6)$. A prime is small if its norm is at most $Y_0$ and large otherwise. Divide the large primes into intervals $(Y,(1+1/t)Y]$ by norm. For a support $\mathfrak{a}$ write $\omega$ for the number of prime factors, $\omega_{\mathrm{sm}}$ for the number of small factors and $\omega_{\mathrm{ray}}$ for the number of large factors in $\mathcal{P}$. Let $\delta_0$ denote the positive density of $\mathcal{P}$. Outside a set of $o(X)$ twists we have
\[
 \omega(\mathfrak{a})\le 2t,\quad \omega_{\mathrm{sm}}(\mathfrak{a})\le\sqrt t,\quad \omega_{\mathrm{ray}}(\mathfrak{a})\ge\delta_0t/2 ,
\]
and each large interval contains at most one prime factor of $\mathfrak{a}$.

The number of supports divisible by a given ideal of norm $a$ is $O(X/a)$. For sufficiently small fixed $\eta>0$, the one- and two-prime counts used in \eqref{CLT} give means $t+O(1)$ and $\delta_0t+O(1)$ for the counts of prime factors and of factors in $\mathcal{P}$ up to norm $X^\eta$, with variances $O(t)$. Larger primes contribute $O(1)$ to each count. For the small factors the expectation is $O(\log t)$, so Markov's inequality bounds the exceptional proportion by $O((\log t)/\sqrt t)$. Summing over pairs of factors in a common large interval bounds the remaining proportion by $O(\sum_Y(\log Y)^{-2})=O(t/\log Y_0)$.

For upper bounds on nonnegative sums replace the norms of large primes by the lower endpoints of their intervals. This enlarges the height cutoff by a factor at most $(1+1/t)^{2t}\le e^2$. For $q_i\in\mathcal{P}$ average uniformly over the choices of $Q_i$ above $q_i$.

Let $b$ be a nonempty product of factors $\sigma a_j$ from small primes, with at most one factor for each $(j,\sigma G_j)$. For $\chi_b$ multiplied by any of the fixed ray characters over $L$, the product $\mathfrak{r}$ of the primes of $K$ outside $S$ below ramified primes is precisely the product of the small primes that occur in $b$. In the range $R<\mathrm{N}\mathfrak{r}\le2R$ apply Lemma~\ref{zero} with $U=(2R)^C$ and $C\epsilon<1/3$. The $O(R^{1/3})$ exceptional products in each dyadic range divide $O(X/R)$ supports each. Excluding their multiples for $R\ge B_0$ therefore removes
\[
 O\left(X\sum_{j\ge0}(2^jB_0)^{-2/3}\right)=O(XB_0^{-2/3})
\]
twists. Below the fixed cutoff apply the prime ideal theorem to the finitely many nonprincipal characters.

Since $\log U=O(1+t^{13/2})$, the sum of $(-1)^{[b/Q]}$ over principal ray primes in a large interval is $O_{B_0}((Y/\log Y)e^{-c_{B_0}t^3})$. Removing primes of relative residue degree greater than one costs $O(\sqrt Y)$. The unsigned count is $\asymp Y/(t\log Y)$ by the fixed-field prime ideal theorem.

Let $D_{\mathrm{big}}$ be generated by the differences at large primes alone and let $c$ be the common image of their conjugate inertia values in $M/D_{\mathrm{big}}$. If $D_{\mathrm{big}}\ne D(x)$, choose a functional $\ell$ on this quotient such that $\ell(\sigma v_j-c)\ne0$ for some small $q_j$ and some $\sigma$. Form
\[
 b=\prod_{q_j\ \text{small}}\ \prod_{\sigma G_j\in G/G_j} (\sigma a_j)^{\ell(\sigma v_j-c)}.
\]
This product is nonempty. At a large $q_i\in\mathcal{P}$ the terms from large primes in the local equation cancel modulo $D_{\mathrm{big}}$, and $\phi_0,\chi_{d_0},U_i$ vanish there. The double cosets in that row are the individual cosets $\sigma G_j$. Applying $\ell$ to the row gives $[b/Q_i]=0$ for the same $b$ at every large $q_i\in\mathcal{P}$ dividing $\mathfrak{a}$.

There are at most $2^{|G|\sqrt t}$ choices of $b$. In each large interval the proportion of principal ray primes $Q$ with $[b/Q]=0$ is at most $2/3$ for large $t$. Independence in the enlarged ranges shows that the number of exceptional supports is
\[
 O\bigl(X\,2^{|G|\sqrt t}(2/3)^{\delta_0t/2}\bigr)=o(X).
\]
We impose $D_{\mathrm{big}}=D(x)$ on the candidate vectors and bound the resulting nonnegative sum by summing over the full enlarged ranges before Fourier expansion.

\subsection{A weighted moment bound}
For each fixed $g$ we construct sets $\mathcal{G}_{X,g}$ containing all but $o_g(X)$ twists such that
\begin{equation}\label{moment}
 \limsup_X X^{-1}\sum_{d\in\mathcal{G}_{X,g}} \sum_{x\in\operatorname{Sel}_2(B^d/K)}2^{-f_{D(x)}}\le2^{C g^2},
\end{equation}
where $f$ is computed for $B=A^g$. Dropping the equations at $S$ gives an upper bound. If \eqref{edge} is nonzero for a pair of large primes, choose the first such pair in a fixed ordering. Fix the other primes, all the vectors and the local types of the pair. Collect all double cosets with nonzero coefficient on this pair into one nonempty product in \eqref{bil}. Every other factor depends on at most one of the two free primes, so the remaining weight is a product of two bounded functions.

If no such pair exists but a large $q_i\in\mathcal{P}$ satisfying \eqref{selfzero} has a nonzero edge to a small prime, take the first such position. Its diagonal term and reciprocity constants vanish, and every lift of $\bar a$ is allowed. The entire dependence on that prime is the sign of a nonempty product $b$ from the small primes, to which the one-variable estimate applies.

In either case the total contribution is $o_{g,B_0}(X)$. Indeed, the total absolute weight of the vectors and local types is at most $\exp(O_g(1+t))$. There are $O(X/(YZ))$ choices for the remaining ideal in the two-variable estimate and $O(X/Y)$ in the one-variable estimate. The sum over the intervals contributes at most a fixed power of $t$, since $\sum_Y1/\log Y\ll t^2$.

Put $s=\dim D$ and $\kappa_i=|(M/D)^{g_i}|$. Fix an affine basis $u_0,\ldots,u_s$ of the coset above $\bar a$. Suppose each $u_j$ occurs more than $2^n$ times at large primes in $\mathcal{P}$. For each $j$ two of these occurrences have the same dual value $R_j$. The vanishing of \eqref{edge} for that pair gives \eqref{selfzero}. Hence $(R_j+r_l)(u_j+v_l)=0$ for every $l$, using the other occurrence if $l$ is a large prime and the second cancellation estimate if it is small. Since the $u_j+v_l$ span $D$, these equations determine $r_l|_D$. There are at most $2^{n(s+1)}$ choices for the $R_j$ and at most $\kappa_l$ extensions of each restriction to an invariant functional.

At a large $q_i\in\mathcal{P}$ each of the $2^s$ elements of the coset occurs with equal probability in the unrestricted product of candidate sets. There are at least $\delta_0t/2$ such primes. The binomial tail bound, summed over the $s+1$ basis elements, gives an exceptional proportion at most $\exp(-c_gt)$. For each exceptional tuple with $D_{\mathrm{big}}=D$, choose at most $2s$ large positions whose conjugate inertia values supply a basis of differences. Specify the dual values there and at all small positions. For any other large position $l$, the vanishing of \eqref{edge} gives
\[
 r_l(v_l+\sigma v_i)=(\sigma r_i)(v_l+\sigma v_i)
\]
for every chosen $i$ and every $\sigma$, since the coefficient is constant on double cosets. Adding two such equations determines $r_l$ on each basis difference. The number of dual tuples is thus at most $2^{2ns+n\sqrt t}\prod_l \kappa_l$, and the exceptional proportion absorbs the extra factor.

The normalization in the Fourier expansion now cancels the weight, since
\[
 2^{-f_D}\prod_i\frac{b_i \kappa_i}{|M^{g_i}|} =2^{-f_D}\prod_i\frac{|(B/D)[2]^{g_i}|}{|M^{g_i}|}=1.
\]
There are at most $2^{n^2}$ choices of $D$ and $2^{O(g)}$ other global choices. To remove the cutoff, choose successive values of $B_0$ tending to infinity. For each value take $X$ large enough that the normalized cancellation error is at most $1/B_0$. The discarded proportion is $O(B_0^{-2/3})+o_g(1)$, and this diagonal choice gives \eqref{moment}.

\begin{proof}[Proof of Proposition~\ref{tail}]
For a tuple of $g$ elements of $X_D$, the joint difference space $H$ lies in $D^g$. The filtration of $A^g$ by the first $i$ factors induces a filtration of $A^g/H$ with quotients $A/D_i'$ for subgroups $D_i'\subseteq D$. Left exactness of two-torsion and of invariants gives $f_H\le\sum_i f_{D_i'}\le gR_D$. Thus on $\dim X_D>R_D+a$ the inner sum in \eqref{moment} is at least $2^{g(\dim X_D-R_D)}>2^{ga}$. Markov's inequality gives the upper bound $O(2^{Cg^2-ga})$ in the limit. For fixed $a$ choose $g=\max(1,\lfloor a/(2C)\rfloor)$ to obtain the Gaussian tail. With $g=1$, a class with $f_{D(x)}\le-a_X$ contributes at least $2^{a_X}$ to the inner sum. Thus at most $O(X2^{-a_X})$ twists in $\mathcal{G}_{X,1}$ contain such a class. The complement of $\mathcal{G}_{X,1}$ has size $o(X)$.

The map from the isogeny Selmer group to $X_D$ has kernel of bounded order by the cohomology sequence for $D\subseteq A[2]$. The isogeny Selmer group surjects onto the kernel in (3). These two maps give the remaining upper bounds.

For stable lattices $P\subset Q$ in $V_2 A$ write $A_P$ for the corresponding isogenous variety, $C_P=\operatorname{Sel}_{2^\infty}(A_P^d/K)$, $F_P=F_{A_P}$ and $k(P,Q)=\log_2|\ker(C_P\to C_Q)|$. Write $P^\vee=\operatorname{Hom}_{\mathbf{Z}_2}(P,\mathbf{Z}_2(1))$ for the lattice of the dual variety. The inclusion $P\subset Q$ gives an isogeny with kernel $Q/P$, and the dual inclusion is $Q^\vee\subset P^\vee$. Local Kummer orthogonality \cite[Proposition B.1]{Ces} and the finite Poitou--Tate order formula give
\begin{equation}\label{ratio}
 k(P,Q)-k(Q^\vee,P^\vee)=F_Q-F_P+O(1).
\end{equation}
At a good unramified prime the ratio of the orders of the local cokernel and kernel is one. At a ramified prime outside $S$ it is $2^{\dim A_Q[2]^{\mathrm{Fr}_q}-\dim A_P[2]^{\mathrm{Fr}_q}}$ by the sign action. At $S$ there are only finitely many local twists.

For any such isogeny the map from its Selmer group onto the kernel on $2^\infty$-Selmer groups has kernel of order at most the order of the rational two-primary torsion on the target. This torsion is killed by two if a good prime outside $S$ ramifies, and is bounded on the remaining finite set of twists.

Choose $D'\subseteq D$ with $f_{D'}=R_D$. The dual kernel in \eqref{ratio} has nonnegative logarithmic order, so the kernel on $2^\infty$-Selmer groups for $A\to A/D'$ has logarithmic order at least $R_D-O(1)$. It is contained in the corresponding kernel for $A\to A/D$ by factorization. The two maps from the isogeny Selmer group give the other lower bounds.
\end{proof}

\section{Multiplicities of cyclic direct summands}\label{lattices}
Write $[P,Q]$ for the interval of stable lattices between $P$ and $Q$ in $V_2A$, including both endpoints. For $T=T_2A$ define
\[
 W_j(T)=\max_{P\in[T,2^{-j}T]}F_P,\qquad Z_T=C_T/(C_T)_{\mathrm{div}} .
\]
For $j\ge1$ set $D_j(T)=2W_j(T)-W_{j-1}(T)-W_{j+1}(T)$. We omit $T$ from $D_j$ and $W_j$ when it is fixed. The Kummer sequences give
\[
 0\longrightarrow A^d(K)\otimes\mathbf{Q}_2/\mathbf{Z}_2 \longrightarrow C_T\longrightarrow \operatorname{Sha}(A^d/K)[2^\infty]\longrightarrow 0.
\]
The first term is divisible, hence injective. Thus $Z_T$ identifies with the quotient of the last term by its divisible part. The finiteness of $C_T[2]$ implies that $Z_T$ is finite, and the projection onto $Z_T$ splits.

To pair $Z_T$ with $Z_{T^\vee}$, choose $n$ so that $2^n$ kills both quotients. Apply \cite[Theorem 1.3]{MS} to $0\to A^d[2^n]\to A^d[2^{2n}]\xrightarrow{2^n}A^d[2^n]\to0$ with the Kummer conditions. At level $n$ the map onto $Z_T$ has kernel equal to the image from level $2n$. Indeed, on the Tate--Shafarevich group multiplication by $2^n$ maps $2^{2n}$-torsion onto the $2^n$-torsion of the divisible part, and rational points lift at every level. The two radicals therefore give a natural perfect pairing of the finite quotients.

Let $m_j(Z_T)$ be the multiplicity of $\mathbf{Z}/2^j\mathbf{Z}$ in the elementary divisor decomposition of $Z_T$. We have
\begin{equation}\label{length}
 \log_2 |C_T[2^j]|=W_j-F_T+O_{\Pr}(1),\qquad m_j(Z_T)=D_j+O_{\Pr}(1)
\end{equation}
jointly for any fixed finite list of levels. Each error $E$ satisfies
\[
 \limsup_{X\to\infty}\Pr_X(|E|>a)\ll e^{-ca^2}.
\]

For any $P\in[T,2^{-j}T]$ the composite $C_T\to C_P\to C_{2^{-j}T}$ identifies with multiplication by $2^j$ after scaling. Hence $\ker(C_T\to C_P)\subseteq C_T[2^j]$, giving the lower bound by \eqref{ratio} at a maximizer. For $j=1$ Proposition~\ref{tail} applied to $D=A[2]$ gives the upper bound. Hence for $P$ attaining $W_1$ we have $\log_2|\operatorname{im}(C_T[2]\to C_P)|=O_{\Pr}(1)$. Multiplication by $2^{j-1}$ induces an injection from the image of $C_T[2^j]$ in $C_P/C_P[2^{j-1}]$ into the image of $C_T[2]$ in $C_P$. Bounding the kernel by $|C_T[2]|$ and applying induction to $C_P[2^{j-1}]$ gives
\[
 \log_2|C_T[2^j]| \le W_1-F_T+W_{j-1}(P)-F_P+O_{\Pr}(1) \le W_j-F_T+O_{\Pr}(1).
\]
Here $F_P=W_1$, and every lattice in $[P,2^{-(j-1)}P]$ lies in $[T,2^{-j}T]$. For a cyclic factor of order $2^a$, the contribution to the logarithm on the left is $\min(a,j)$. Its second difference, with the sign convention of $D_j$, is one at $j=a$ and zero elsewhere. The divisible part contributes a linear function of $j$. This proves the multiplicity formula. All intermediate lattices belong to the finite interval $[T,2^{-j}T]$. Taking the union bound over these lattices and the finitely many levels gives the stated tail even when the maximizing lattice varies with the twist.

\subsection{Ordering the weights}
Let $\Gamma$ be a finite Galois quotient through which the actions on the finitely many $P/2P$ under consideration factor. Put $w_P(g)=\dim(P/2P)^g$ and $\mathbb{E}_{\Gamma} w=|\Gamma|^{-1}\sum_{g\in\Gamma}w(g)$. Then
\begin{equation}\label{CLT}
 \left((F_P-t\mathbb{E}_{\Gamma} w_P)/\sqrt t\right)_P \ \Longrightarrow\ (G_P)_P,\qquad \mathbb{E} G_PG_Q=\mathbb{E}_{\Gamma}(w_Pw_Q),\quad t=\log\log X ,
\end{equation}
where the limit is centered Gaussian. Moreover counts of prime factors in finitely many disjoint ranges $a(\log X)^u<\log\mathrm{N} q\le b(\log X)^u$, $0<u<1$ fixed, are asymptotically independent Poisson variables of means $\log(b/a)$, independent of the Gaussian. The same holds with a fixed ray quotient condition and height cutoffs $X^{1-o(1)}$.

To prove these assertions by moments, fix the order of the moment and truncate the additive sums at $X^\eta$, where $\eta>0$ is sufficiently small in terms of the order. The omitted part is $O(1/\eta)$. For a squarefree product $\mathfrak{b}$ of primes in the truncated sums, the proportion of ideals divisible by $\mathfrak{b}$ is
\[
 \prod_{q\mid\mathfrak{b}}\frac{1}{1+\mathrm{N} q} +O\bigl((\mathrm{N}\mathfrak{b})^C X^{-c}\bigr)
\]
for fixed positive $C,c$. To obtain this estimate, count ideals in the translated ray class by lattice points in a fundamental region for the units, with boundary error $O(Y^{1-1/[K:\mathbf{Q}]})$ at norm $Y$, or $O(1)$ in degree one. Exclude primes of $\mathfrak{b}$ by inclusion-exclusion and squares by M\"obius inversion, truncating the square divisor norm at $X^{c'}$ for sufficiently small $c'>0$. The normalized tail is $O(X^{-c'})$.

Thus after decreasing $\eta$ all summed errors tend to zero, also after inserting any fixed falling factorials of the range counts, whose prime products are $X^{o(1)}$. The range counts have bounded moments of every fixed order, so deleting these ranges from the additive sums does not affect the normalized limit. The resulting joint moments agree up to $o(1)$ with those for independent Bernoulli variables of parameters $(1+\mathrm{N} q)^{-1}$.

For the independent variables put $p_q=(1+\mathrm{N} q)^{-1}$. Chebotarev and partial summation give the mean $t\mathbb{E}_{\Gamma} w_P+O(1)$ and the covariance
\[
 \sum_{\mathrm{N} q\le X^\eta}p_q(1-p_q)w_P(\mathrm{Fr}_q)w_Q(\mathrm{Fr}_q) =t\mathbb{E}_{\Gamma}(w_Pw_Q)+O(1).
\]
In the centered moment of order $k$, singleton blocks vanish and each other block contributes $O(t)$. A partition with fewer than $k/2$ blocks thus contributes $o(1)$ after normalization. The pair partitions give the Gaussian moments, and the falling factorial moments of the disjoint range counts give the independent Poisson laws. This proves \eqref{CLT} and the independence assertions.

For the finitely many lattice comparisons used below, fix a region of positive limiting probability on which the signs of all weight differences and candidate second differences are constant. For some $\delta>0$ we may require that every such difference arising from a nonzero class function have absolute value at least $\delta\sqrt t$. By \eqref{CLT}, the limiting variance for each nonzero class function is positive. The corresponding hyperplane has Gaussian measure zero. Removing sufficiently small neighborhoods of these finitely many hyperplanes leaves a set of positive measure, on which weights can coincide only if their class functions agree.

A split prime contributes the same dimension to all lattices in a given representation, so adjoining split primes preserves all these comparisons.

\subsection{Extremal lattices}
The inequality
\[
 F_P+F_Q\le F_{P\cap Q}+F_{P+Q}
\]
follows by reduction of the lattice exact sequence and left exactness of invariants.

To show that the weight attains its maximum, decompose $V_2 A$ into irreducible summands by Faltings' semisimplicity theorem \cite{Fal}. Each summand admits only finitely many homothety classes of stable lattices. Indeed, scale the lattices in a summand so that
\[
 P\subseteq T_0,\qquad P\not\subseteq 2T_0
\]
for a fixed reference lattice $T_0$. If the indices were unbounded, choose a sequence along which they tend to infinity.

By compactness of the general linear group over $\mathbf{Z}_2$, pass to a subsequence with convergent elementary divisor bases and with each exponent constant or tending to infinity. In the limiting basis, take the submodule spanned by the vectors with finite exponents, scaled by the corresponding powers of two. Its image modulo any fixed power of two agrees with that of every sufficiently late lattice in the subsequence. It is therefore stable. The normalization gives at least one finite exponent, and unbounded index gives at least one infinite exponent. The rational span is nonzero and proper, contradicting irreducibility.

Filtering a lattice by the rational summands bounds its weight by the sum of the maximal weights on the summands. A direct sum attains this bound. Call a lattice of maximal weight optimal. The lattice inequality shows that intersections and sums of optimal lattices are optimal.

Choose an optimal direct sum $O_0$ and $s$ with $2^sO_0\subseteq T\subseteq 2^{-s}O_0$. Intersecting any optimal lattice above $T$ with $2^{-s}O_0$ gives another such lattice. Likewise adding $2^sO_0$ to any optimal lattice below $T$ preserves optimality. Thus the least optimal lattice $O$ above $T$ and the greatest one $I$ below $T$ are respectively the intersection and the sum of the optimal lattices in
\[
 [T,2^{-s}O_0]\qquad\text{and}\qquad [2^sO_0,T].
\]
There are only finitely many possible choices of $O_0$ up to scaling each summand. We include all these intervals, their duals and the required neighbors in the comparisons defining the region.

Integral equivariant maps of Tate modules act on the Selmer groups by the integral Hom theorem, since at each finite level they are reductions of algebraic homomorphisms.

With $I$ and $O$ as above, define $h$ by
\[
 I\subseteq T\subseteq O,\qquad h=\min\{j\ge0:2^jO\subseteq I\}.
\]
Equivalently, $h$ is the first $j$ for which $W_j$ is globally maximal. Indeed, if $P\in[T,2^{-j}T]$ is optimal, then $O\subseteq P$ and $2^jP\subseteq I$. Conversely $2^jO\subseteq I$ puts $O$ in that interval. If $P$ has strictly greater weight than every other lattice in $[P,Q]$, then
\begin{equation}\label{strict}
 k(P,Q)=O(1)
\end{equation}
for all but $o(X)$ twists in the chosen region. Since $\ker(C_P\to C_Q)$ has bounded exponent, it suffices to bound the dimension of its two-torsion. Lift this two-torsion to the first Selmer group at $P$. The images of the lifts in the first Selmer group at $Q$ lie in the kernel of the map to $C_Q$. Rational two-primary torsion at $Q$ bounds the dimension of this kernel. We may therefore restrict to a subspace of bounded codimension on which all these images vanish.

For each such lift $x$ we have $D(x)\subseteq(Q\cap2^{-1}P)/P$. For $D(x)\ne0$ the strict weight inequality gives a deficit of at least $\delta\sqrt t$. Proposition~\ref{tail} excludes such lifts outside a set of $o(X)$ twists. When $D(x)=0$, the common inertia value belongs to a fixed finite space. Two lifts with this value differ by a class unramified outside $S$, and the space of such classes has bounded dimension. This proves \eqref{strict}. The map $C_P\to C_Q$ is surjective on divisible parts, since it divides multiplication by a power of two. Thus its kernel maps onto the kernel on $Z$. By the perfect pairing, the latter kernel is dual to the cokernel on the dual finite quotients. In particular \eqref{strict} also bounds the order of the cokernel of $C_{Q^\vee}\to C_{P^\vee}$.

Consider the factorization
\[
 T\xrightarrow{\,f\,}O\xrightarrow{\,u=2^h\,}I \xrightarrow{\,g\,}T,\qquad guf=2^h ,
\]
where $f$ and $g$ are the inclusions. The only optimal lattice in $[I,T]$ is $I$, and the only one in $[T,O]$ is $O$. Since $F_{P^\vee}=F_P$ by equality of the fixed dimensions on a module and its dual, \eqref{strict} applies to $[I,T]$ and $[O^\vee,T^\vee]$. Thus on $Z$ both $\ker g$ and $\operatorname{coker} f$ have bounded order. Moreover $\bar u\colon O/2O\to I/2I$ is nonzero by minimality of $h$ if $h>0$, and is the identity if $h=0$.

Write
\[
 I_b(P)=\operatorname{im}\bigl(\operatorname{Sel}_{2^b}(A_P^d/K) \xrightarrow{\,2^{b-1}\,}\operatorname{Sel}_2(A_P^d/K)\bigr).
\]
The finite Cassels--Tate pairing $\beta_b^P$ on $I_b(P)\times I_b(P^\vee)$ has radicals $I_{b+1}(P)$ and $I_{b+1}(P^\vee)$ by \eqref{pair} below, in the notation of \cite[Lemma 2.1]{NC}. For $b\ge1$,
\begin{align}
 m_{b+h}(Z_T)&=m_b(\operatorname{im}(u:Z_O\to Z_I))+O(1)\notag\\
 &\ge\operatorname{rank}\big(\beta_b^I(u_*x,y): I_b(O)\times I_b(I^\vee)\to\mathbf{F}_2\big)-O(1).\label{long}
\end{align}
Indeed, $\operatorname{im}(guf)=2^hZ_T$ and $m_b(2^hZ_T)=m_{b+h}(Z_T)$. Passing from $\operatorname{im}u$ to $\operatorname{im}(uf)$ costs at most $|\operatorname{coker}f|$ in index, and applying $g$ removes a kernel of order at most $|\ker g|$. These changes affect each logarithmic torsion order by $O(1)$, hence also its second difference.

For a finite abelian two-group $E$ put $\mathcal{F}_b(E)=2^{b-1}E[2^b]$. Kummer exactness maps $I_b(P)$ onto $\mathcal{F}_b(Z_P)$ with kernel contained in every $I_{b'}(P)$, since classes in the divisible part and classes of rational points lift at every level. By the left radical formula the rank in \eqref{long} is
\[
 \dim\frac{u\mathcal{F}_b(Z_O)+\mathcal{F}_{b+1}(Z_I)} {\mathcal{F}_{b+1}(Z_I)} .
\]
Put $E=\operatorname{im}u$. Since $u\mathcal{F}_b(Z_O)\subseteq\mathcal{F}_b(E)$ and $\mathcal{F}_{b+1}(E)\subseteq\mathcal{F}_{b+1}(Z_I)$, the displayed dimension is at most $\dim(\mathcal{F}_b(E)/\mathcal{F}_{b+1}(E))=m_b(E)$.

\subsection{Cyclic factors of small order}
Let $P_j,Q_j$ be the least and greatest maximizers in $[T,2^{-j}T]$. For either sequence $L_j$ one has $L_j\subseteq L_{j+1}\subseteq 2^{-1}L_j$. Indeed, $L_j\cap L_{j+1}$ belongs to the first interval and $L_j+L_{j+1}$ to the second. The lattice inequality forces both to maximize on their respective intervals. Minimality of $P_j$ or maximality of $Q_{j+1}$ gives the first inclusion. The same argument with $2L_{j+1}$ and $L_j$ gives the second, using the intervals $[2T,2^{-j}T]$ and $[T,2^{-j}T]$.

Use subscripts $-$ and $+$ for $j-1$ and $j+1$. The lattices
\[
 (2^{-1}P_-)\cap P_+,\qquad P_-+2P_+
\]
lie in $[T,2^{-j}T]$. The sum of their weights is at least $W_{j-1}+W_{j+1}$ by the lattice inequality and invariance under homothety. Thus $D_j\ge0$. The successive increments of $W_j$ are nonnegative and nonincreasing. If one increment vanishes, all later increments vanish. Hence $W_j$ increases strictly up to $j=h$, and $D_h>0$ if $h>0$. Whenever $D_j>0$ on the chosen region, we have $D_j\ge\delta\sqrt t$. By \eqref{length}, for each fixed $M$ the inequality $m_j(Z_T)\ge M$ then holds with at most $o(X)$ exceptions.

If $j<h$ and $D_j=0$, both exchanged lattices maximize, as do the two obtained using $Q$ in place of $P$. By the inclusions just proved, $P_-+2P_+\subseteq P_j$ and $Q_j\subseteq Q_+\cap2^{-1}Q_-$. Extremality therefore gives
\[
 P_j=P_-+2P_+,\qquad Q_j=Q_+\cap2^{-1}Q_-,\qquad P_j\subseteq R:=Q_-+2Q_+\subsetneq Q_j,\quad 2Q_j\subseteq R .
\]
Since $4Q_+\subseteq Q_-$, the quotient $Q_+/Q_-$ has exponent dividing four. On a cyclic factor of order two, $Q_j/Q_-=(Q_+/Q_-)[2]$ is the whole factor, whereas $R/Q_-=2(Q_+/Q_-)$ is zero there. Thus $R=Q_j$ would force every elementary divisor exponent to be zero or two. In a basis of $Q_+$ adapted to these divisors, the block of the action from the exponent-zero summand to the exponent-two summand is divisible by four. Passing to $Q_j$ scales the second summand by two, so the residual action becomes block diagonal. For each group element the fixed space of the block triangular action has dimension at most the sum of the fixed dimensions on its diagonal blocks. Thus $F_{Q_j}\ge F_{Q_+}$, contradicting $W_j<W_{j+1}$.

For $P=P_j$ and $Q=Q_j$ let $\mathcal{S}(Q/P)$ be the Selmer group of $A_P^d\to A_Q^d$. Let $n_0$ be the dimension of the image of $\mathcal{S}(Q/P)$ under projection to $\mathcal{S}(Q/R)$ followed by evaluation on inertia at any chosen primes of $\mathcal{P}$ dividing the support. Then
\begin{equation}\label{short}
 m_j(Z_T)\ge n_0-O(1).
\end{equation}
Consider the inclusions
\[
 T\subseteq P\subseteq R\subseteq Q\subseteq2^{-j}T
\]
and the induced maps on $C$. By naturality, the image of $\mathcal{S}(Q/P)$ in $C_P$ maps to $C_R$ through $\mathcal{S}(Q/R)$. The kernel of $\mathcal{S}(Q/R)\to C_R$ has bounded order by the rational torsion bound at $Q$. Thus the image in $C_R$ has logarithmic order at least $n_0-O(1)$.

Minimality of $P$ gives \eqref{strict} for $[P^\vee,T^\vee]$, so $C_T\to C_P$ has bounded cokernel. Up to bounded index the classes just counted lift to $C_T$. Each lift dies in $C_Q$, hence also in $C_{2^{-j}T}$, so it belongs to $C_T[2^j]$. Consequently
\[
 \log_2|\operatorname{im}(C_T[2^j]\to C_R)|\ge n_0-O(1).
\]

For the reverse estimate, $C_T[2^{j-1}]$ maps into the kernel for $[Q_-,2^{-(j-1)}T]$, of bounded order by maximality of $Q_-$ and \eqref{strict}. Likewise $C_T[2^{j+1}]$ has bounded image in $C_{Q_+}$. The composite $T\xrightarrow{2}T\hookrightarrow R$ also factors as
\[
 T\hookrightarrow Q_+\xrightarrow{2}2Q_+\hookrightarrow R.
\]
Since $Q_-\subseteq R$, both $C_T[2^{j-1}]$ and $2C_T[2^{j+1}]$ have bounded image in $C_R$. It follows that
\[
 \log_2|\operatorname{im}(C_T[2^j]\to C_R)| \le \dim\frac{C_T[2^j]}{C_T[2^{j-1}]+2C_T[2^{j+1}]}+O(1).
\]
The first subgroup in the denominator accounts for all shorter factors, and the second contains the $2^j$-torsion of every longer factor and of the divisible part. Each factor of order $2^j$ contributes one dimension. Thus the quotient has dimension $m_j(Z_T)$, proving \eqref{short}.

\section{Simultaneous inertia values}
Call an interval $[P,Q]$ admissible if its two ends both maximize the weight on it. We use the intervals in \eqref{short}, the full torsion intervals at optimal lattices, and their subquotients described below. Enlarge the fixed splitting field and $S$ for this finite list. Equal weights at the two ends agree prime by prime by the choice of region. For $H=Q/P$ the subgroups $2^iH,H[2^i]$ and the corresponding quotients again give admissible intervals. The lattice inequality gives $F_{P+2^iQ}+F_{2^{-i}P\cap Q}\ge F_P+F_Q$. Both lattices belong to $[P,Q]$, so each attains the maximum. Duality and iteration give the assertion for the remaining intervals.

Let $\mathcal{K}_v(H)$ be the group of cocycles representing the isogeny Kummer condition. For an inclusion of kernels, the two maps to the first cohomology of the common source variety commute with inclusion. Since the Kummer conditions are the kernels of these maps, the smaller condition is the inverse image of the larger one. For a quotient of kernels the two isogenies have the same target. Lifting a common target point and adjusting by a coboundary shows that the larger condition maps onto the quotient condition. For $v\notin S$ we have
\begin{equation}\label{local}
 |\mathcal{K}_v(H)|=|H|,\qquad \mathcal{K}_v(H)\cap C^1(K_v,2^iH^d)=2^i\mathcal{K}_v(H).
\end{equation}
At unramified places the value on Frobenius parametrizes the unramified cocycles. At ramified places the local ratio in \eqref{ratio} is one because the endpoints have equal fixed dimensions. Hence the Kummer image has order $|H^d(K_v)|$ and the coboundaries have order $|H|/|H^d(K_v)|$. This proves the first equality. For the second, the inverse image property identifies the intersection with $\mathcal{K}_v(2^iH)$ and the kernel of multiplication by $2^i$ with $\mathcal{K}_v(H[2^i])$. The image is contained in the intersection and has order $|H|/|H[2^i]|=|2^iH|$, which is the order of the intersection.

Suppose $2H=0$. At a ramified prime $q\notin S$ with Frobenius $g_q$ on $H$ write $E_q\subset H^{g_q}$ for the allowed inertia values and $U_q\subset H_{g_q}$ for the unramified part. Use $E'_q,U'_q$ for the analogous spaces for the dual condition. Local duality and \eqref{local} give
\[
 H_{g_q}/U_q\simeq (E'_q)^*,\qquad\dim E_q=\dim E'_q .
\]
Indeed, an unramified class pairs with a dual class by evaluation on its inertia value. Local orthogonality identifies $U_q$ with the annihilator of $E'_q$. Also $\dim U_q+\dim E_q=\dim H^{g_q}$ by \eqref{local}, giving the dimension assertion.

An unramified quadratic twist preserves these spaces. It changes the map $E_q\to H_{g_q}/U_q$ by the natural projection multiplied by the character value on Frobenius. To see this, represent the target point modulo the isogeny image by $w/2$ with $w\in Q$ fixed modulo $2Q$. Its lift $w/2\bmod P$ has inertia value $w\bmod P$. Changing the sign of Frobenius adds this same element to the Frobenius value.

At $q\in\mathcal{P}$ we have $E_q=H$ and $U_q=0$, and the untwisted term from the lift of $w/2$ vanishes. The equations of \S\ref{first} define a square matrix
\[
 \bigoplus_q E_q\longrightarrow\bigoplus_q(E'_q)^* ,
\]
where $q$ runs over the ramified primes outside $S$. The global classes unramified outside $S$ contribute a bounded number of variables, and the local conditions at $S$ impose a bounded number of equations. Thus the matrix kernel and the inertia image of $\mathcal{S}(H)$ meet in bounded codimension in each. The kernel of inertia evaluation consists of classes unramified outside $S$, hence has bounded dimension.

By admissibility $R_H=0$ for $H\subseteq A_P[2]$, so Proposition~\ref{tail} gives $\dim\mathcal{S}(H)=O_{\Pr}(1)$ on the region. For any pair of positions with at least one prime in $\mathcal{P}$, reciprocity identifies the reverse block with the transpose of the corresponding block for the dual system.

\begin{proposition}\label{sampleprop}
Fix a finite list of elementary intervals as above, together with their duals, and an integer $B\ge1$. For each fixed $r\ge1$ consider the uniform measure on the marked twists counted in \eqref{mass} below. Each twist has $r$ ordinary marked primes, an auxiliary marked prime $*$ and $B$ additional marked primes. There are constants $C,D$ independent of $r$ such that, with lower probability at least $e^{-Cr^2}$ as $X\to\infty$, all the evaluation maps $\mathcal{S}(H)\to H^r$ at the ordinary inertia generators simultaneously have kernel and cokernel of dimension at most $D$.
\end{proposition}
\begin{proof}
Write $T_X=\log X$. Use ranges $aT_X^u<\log\mathrm{N} q\le bT_X^u$ with common constants $0<a<b$ and distinct exponents chosen as follows.
\[
 \begin{array}{c|c|c}
 \text{marks}&\text{number of ranges used}&u\\ \hline
 \text{ordinary}&r\text{ of }M_0=2r^2&(1/4,1/2)\\
 *&1&3/5\\
 \text{additional}&B&(2/3,4/5)
 \end{array}
\]
In each chosen range mark a prime $q\in\mathcal{P}$ together with a prime of $L$ of absolute degree one above it. Call the choice above $q$ an orientation. Use complete intervals $(Y,\lambda Y]$ in each range, where $\lambda=1+1/(r+B+1)$ and $Y$ is a power of $\lambda$.

Write $\mathfrak{n}$ for the product of the unmarked prime factors. It must avoid each selected range enlarged by replacing $a,b$ by $a',b'$ with $0<a'<a<b<b'$. Impose the weight inequalities of \S\ref{lattices} and the bound
\[
 \mathrm{N}\mathfrak{n}\prod_{\text{marked intervals}}(\lambda Y)\le X/c(w).
\]
This bound depends only on the intervals and $\mathfrak{n}$. Take $\mathfrak{n}$ in the prescribed ray quotient and choose $d_0$ to obtain the local data $w$. Each marked factor is locally square at $S$, and $\chi_{d_0}$ vanishes at the marks by reciprocity.

Let $\xi$ be the principal ray density over $L$, $\beta=a'/b'$, $\alpha_\lambda=\xi\log(b/a)(\lambda-1)/\log\lambda$. If $P(Y)$ is the number of oriented choices then $P(Y)\sim\xi(\lambda-1)Y/\log Y$ and $\sum_Y P(Y)/Y\sim\alpha_\lambda$ in each range. Fix the $r$ ordinary ranges and the lower endpoints $Y_i$ of all $k=r+B+1$ intervals. The cutoff for $\mathrm{N}\mathfrak{n}$ is $X^{1-o(1)}$ uniformly in these choices. By \eqref{CLT} the probability of avoiding all $k$ enlarged ranges tends to $\exp(-k\log(b'/a'))=\beta^k$, independently of the weight comparisons. The marked primes split, so they preserve those comparisons. The number of choices, including the orientations and the lifts to $d$, is therefore
\[
 (c_0+o_r(1))X\beta^k\prod_{i=1}^k\frac{P(Y_i)}{\lambda Y_i},
\]
where $c_0$ depends on the local data, the height and the region. Summing over the intervals and ordinary ranges gives
\begin{equation}\label{mass}
 (c_0+o_r(1))X\binom{M_0}r (\beta\alpha_\lambda/\lambda)^{r+B+1},\qquad c_0>0
\end{equation}
with $c_0$ independent of $r$. Each orientation has the same weight. The exclusion from the enlarged ranges makes the marked prime in each selected range unique, so a character occurs at most $\binom{M_0}r[L:K]^{r+B+1}$ times.

\emph{Two comparisons of residue symbols.} Let $\mathcal{I}$ index the ordinary marks and $\mathcal{J}$ the prime divisors of $\mathfrak{n}$ and the $B$ additional marks. An edge is the vector of residue symbols indexed by the double cosets for two positions. Write $\mathbf{x}$ for the edges within $\mathcal{I}\cup\{*\}$ and $\mathbf{y}$ for the edges from $\mathcal{I}\cup\{*\}$ to $\mathcal{J}$. The diagonal datum at $i\in \mathcal{I}\cup\{*\}$ is the single-prime term $\Theta_i$ of \S\ref{first}.

For $|f|\le1$ each of the following replacements in the arithmetic sum over \eqref{mass} changes the sum by $o_r(X)$. In both cases $f$ may depend on the marked intervals and all data on $\mathcal{J}$, including the primes themselves.
\begin{enumerate}
\item For $f=f(\mathbf{y})$ replace the external edges $\mathbf{y}$ by independent uniform bits in each coset coordinate.
\item For $f=f(\mathbf{x},\mathbf{y},(\Theta_i)_i)$ retain $\mathbf{y}$ and the diagonal data. Replace the internal edges $\mathbf{x}$ by independent uniform elements of $\mathbf{F}_2[G]$, using one orientation per pair and inversion in the reverse direction.
\end{enumerate}

For (2), fix the data on $\mathcal{J}$ and sum over the possible $\Theta_i$, inserting a single-prime indicator for each prescribed value. With the diagonal data suppressed, the joint Fourier expansion in $(\mathbf{x},\mathbf{y})$ gives
\[
 f(\mathbf{x},\mathbf{y})- \mathbb{E}_{\mathbf{x}'} f(\mathbf{x}',\mathbf{y}) =\sum_{\eta\ne0}\sum_{\nu} \widehat f(\eta,\nu) (-1)^{\langle\eta,\mathbf{x}\rangle+\langle\nu,\mathbf{y}\rangle}, \qquad |\widehat f(\eta,\nu)|\le1 .
\]
The normalized coefficients are averages over both sets of edge variables. In particular, prescribing the diagonal data makes the coefficients independent of the primes at the internal endpoints.

Call an edge active if its frequency is nonzero. In each summand choose an active internal edge and fix the primes other than its two endpoints. The character on this edge is a nonempty product of distinct residue signs. Every other character in the summand involves at most one free endpoint, as does each indicator prescribing a diagonal value. The height bound is constant on the chosen intervals. Collecting the factors at each endpoint gives two weights of modulus at most one. Thus \eqref{bil} applies.

Each edge has at most $|G|$ binary coordinates. There are $\binom{r+1}{2}$ internal edges and $(r+1)(B+\omega(\mathfrak{n}))$ external edges, where $\omega(\mathfrak{n})$ counts distinct prime divisors. Including the choices of the $\Theta_i$, the number of terms is bounded by
\[
 2^{O_r(1)} \Lambda_r^{\omega(\mathfrak{n})},\qquad \Lambda_r=2^{(r+1)|G|}.
\]
Expanding $\prod_{\mathrm{N} q\le V}(1+(D-1)\mathbf{1}_{q\mid\mathfrak{n}})$ and counting multiples of each squarefree divisor gives, for $D\ge1$,
\[
 \sum_{\mathrm{N}\mathfrak{n}\le Y} D^{\#\{q\mid\mathfrak{n}:\mathrm{N} q\le V\}} \ll Y\prod_{\mathrm{N} q\le V}\left(1+\frac{D-1}{\mathrm{N} q}\right) \ll_D Y(1+\log V)^{O_D(1)}.
\]
Take $V=X$ and $Y=X/(c(w)\prod_i\lambda Y_i)$, with the product over the marked intervals. Both free primes lie in ranges with exponent greater than $1/4$. Thus \eqref{bil} and the prime counts bound the sum over the marked primes for each term by $O_r(\exp(-cT_X^{1/8})\prod_i(Y_i/\log Y_i))$. Summing first over $\mathfrak{n}$ and then over the intervals, using $\sum_Y1/\log Y=O_r(1)$ in each range, gives a total error
\[
 O_r\bigl(X(1+\log X)^{O_r(1)}\exp(-cT_X^{1/8})\bigr)=o_r(X).
\]

For (1), expand in all the external edges. Only nonzero frequencies remain in the difference. Choose an active edge whose $\mathcal{J}$ endpoint has largest norm among the active $\mathcal{J}$ endpoints. If the norm of this endpoint exceeds the smallest marked scale, the preceding estimate with $V=X$ applies. Otherwise, for an endpoint of norm in $(Y,2Y]$ we take $V=2Y$, since every active $\mathcal{J}$ endpoint has norm at most $2Y$.

Once the other primes are fixed, the Fourier coefficient depends only on the free $\mathcal{J}$ endpoint and can be included in its weight. The remaining ideal count is at most a constant times $X$ divided by the product of the fixed interval lower endpoints, including $Y$. The contribution from $Y\ge Y_1$ is
\[
 \ll_r X\sum_{Y\ge Y_1\ {\mathrm{dyadic}}} (1+\log Y)^{O_r(1)}e^{-c\sqrt{\log Y}}=o_{Y_1\to\infty}(X).
\]
For fixed $Y_1$, only finitely many active $\mathcal{J}$ endpoints remain. Sum over a marked prime incident to an active edge. The character in this variable ramifies above a prime of the fixed support, so multiplication by a ray character leaves it nonprincipal. The test function in the first comparison is independent of the diagonal terms at the marks. The prime ideal theorem therefore gives an error $o_{r,Y_1}(X)$. Dividing by $X$, letting $X\to\infty$ and then letting $Y_1\to\infty$ proves the first comparison.

\emph{The nullity of the complementary block.} The principal $\mathcal{J}$ block $B_H$ depends on the replaced external edges only by their total augmentation $z_q$ at each $q\in \mathcal{J}$. Under the first replacement, with probability at least one half all these blocks have nullity at most a constant $D_0$ independent of $r$.

Indeed, the joint law of the $z_q$ is the same as if only the auxiliary mark $*$ contributed. Delete the ordinary marks and replace the auxiliary interval by the one with lower endpoint
\[
 \widetilde Y_*=Y_*\prod_{i\in \mathcal{I}}Y_i,\qquad \frac{P(Y_*)}{P(\widetilde Y_*)}\sim\prod_{i\in \mathcal{I}}Y_i^{-1}.
\]
The asymptotic is uniform, and the new interval lies inside the enlarged auxiliary range since the ordinary exponents are smaller. The compressed height is at most $X$.

For fixed compressed data and a choice of the deleted intervals, the old auxiliary interval is unique, since all lower endpoints are powers of $\lambda$. Summing over those intervals and their oriented primes costs at most
\[
 (1+o_r(1))\prod_{i\in \mathcal{I}}\sum_{Y_i}\frac{P(Y_i)}{Y_i} =(1+o_r(1))\alpha_\lambda^r .
\]
This bound is independent of the new auxiliary prime in its interval.

The first replacement in reverse for this prime restores actual arithmetic symbols. The block now comes from the compressed matrix by deleting boundedly many rows and columns. By Proposition~\ref{tail}, the number of compressed supports for which some block has nullity greater than $D_0$ for some lift is $O(Xe^{-cD_0^2})+o(X)$, since the number of lifts is bounded.

Let $E_0$ count the empty enlarged ordinary ranges on a compressed support. There are at most $\binom{E_0}r$ deletion choices, and only $[L:K]^{B+1}$ orientations left. Under unrestricted squarefree counting $E_0$ tends to $\mathrm{Bin}(M_0,\beta)$. Hence
\[
 \lim_X\frac{\mathbb{E}\binom{E_0}r^2} {\binom{M_0}r^2\beta^{2r}} =\mathbb{E}\beta^{-|\mathcal{I}_1\cap \mathcal{I}_2|} \le\exp((\beta^{-1}-1)r^2/M_0),
\]
where $\mathcal{I}_1,\mathcal{I}_2$ are independent uniform $r$-subsets of the $M_0$ ranges. To obtain the inequality, expand $\prod_{i\in \mathcal{I}_1}(1+(\beta^{-1}-1)\mathbf{1}_{i\in \mathcal{I}_2})$. A fixed set of $l$ indices lies in $\mathcal{I}_2$ with probability $(r)_l/(M_0)_l\le(r/M_0)^l$. Since $M_0=2r^2$, the normalized second moment is bounded independently of $r$. Cauchy--Schwarz applied to $\binom{E_0}r$ and the exceptional indicator bounds the exceptional count by
\[
 \ll X\alpha_\lambda^r\binom{M_0}r\beta^r e^{-c'D_0^2}+o_r(X).
\]
Dividing by \eqref{mass} leaves a factor $\lambda^{r+B+1}(\beta\alpha_\lambda)^{-B-1}$, bounded independently of $r$ since $\lambda^{r+B+1}\le e$ and $\alpha_\lambda\ge\xi\log(b/a)$. Thus a single $D_0$ suffices for all $r$.

\emph{The ordinary inertia map.} Conditional on the data on $\mathcal{J}$ and the augmentations $(z_q)_{q\in \mathcal{J}}$, the external edges from $\mathcal{I}$ remain uniform, since $*$ supplies an independent augmentation at each $q$. Denote the blocks from $\mathcal{J}$ to $\mathcal{I}$ and from $\mathcal{I}$ to $\mathcal{J}$ by $W_H$ and $V_H$, respectively. Choose $P_H$ as a function of $B_H$ alone, with $B_HP_HB_H=B_H$. Require zero external augmentation sum at each ordinary position and
\[
 W_H\ker B_H=0,\qquad \operatorname{im} V_H\subseteq\operatorname{im} B_H,\qquad W_HP_HV_H=0
\]
for every interval. The two conditions involving $\ker B_H$ and $\operatorname{im}B_H$ impose $O(rD_0)$ linear equations. The last matrix identity imposes $O(r^2)$ quadratic equations. Together with the augmentation conditions their joint indicator has degree $O(r^2+rD_0)$ and equals one at the origin.

A nonzero Boolean polynomial in $n$ variables of degree at most $a$ is nonzero at least $2^{n-a}$ times. For a nonconstant polynomial choose a nonzero first difference. This is a polynomial of degree at most $a-1$ in $n-1$ variables. Each point in its support has a lift in the support of the original polynomial, giving the bound by induction. Thus the external conditions, including the nullity bounds on $B_H$, hold with probability at least $2^{-O(r^2)}$ under the first replacement. Their indicator depends only on the data on $\mathcal{J}$ and the external edges. The first comparison gives the same lower bound up to $o_r(1)$ for the arithmetic sample.

Under (2) retain the external event and the actual diagonal values. Group the ordinary primes by the diagonal group ring element $\Theta=\Theta^*$. In each group take the largest even initial segment in a fixed ordering. Set every edge within that segment equal to $\Theta$ and all other internal edges, including those incident to $*$, equal to zero. Each $\Theta$ has augmentation zero, so the total augmentation in every ordinary row is zero. On each selected subset all blocks equal the action of $\Theta$ on $H$. The rank there is at most $\dim H$. There are at most $2^{|G|}$ groups and one unused prime per group, so the ordinary block has bounded rank. For every choice of the retained data satisfying the external conditions, the probability of the prescribed internal edges is $2^{-|G|\binom{r+1}2}$. Applying the second comparison to the joint indicator gives lower probability $e^{-O(r^2)}$ in the arithmetic sample.

Let $C_H$ denote the ordinary block. For $v\in\ker C_H$ set the auxiliary coordinate to zero. In the order $\mathcal{I},\mathcal{J}$ the remaining equations are satisfied by
\[
 \begin{pmatrix} C_H&W_H\\ V_H&B_H\end{pmatrix} \binom{v}{-P_HV_Hv} =\binom{-W_HP_HV_Hv}{(1-B_HP_H)V_Hv} =0.
\]
Indeed $W_HP_HV_H=0$ and $B_HP_H$ fixes $\operatorname{im} V_H$. The auxiliary rows and the conditions at $S$ impose only boundedly many further equations. Since $C_H$ has bounded rank, the image of ordinary evaluation has bounded codimension.

For the kernel estimate, set the ordinary coordinates to zero. Fixing the auxiliary coordinates determines the $\mathcal{J}$ coordinates modulo $\ker B_H$. Both $\dim\ker B_H$ and the dimension of the kernel of inertia evaluation are bounded. This proves both assertions for every interval in the list.
\end{proof}

\section{Lifting through an isogeny kernel}\label{lifting}
Fix an admissible interval and put
\[
 H=Q/P,\qquad H^{(b)}=H/2^bH,\qquad L_i=2^iH/2^{i+1}H .
\]
All Selmer groups in this section use the same twist. For each $b\ge1$ put
\[
 X_b=\operatorname{im}\bigl(\mathcal{S}(H^{(b)})\to\mathcal{S}(L_0)\bigr).
\]
When $L_b\ne0$ define
\[
 M'_b=(2H^{(b+1)})^\vee,\qquad Y_b=\operatorname{im}\bigl(\mathcal{S}(M'_b)\to\mathcal{S}(L_b^\vee)\bigr).
\]
The map defining $Y_b$ is restriction to $L_b=2^bH^{(b+1)}$. The finite pairing for the top row of
\[
 \begin{array}{ccccccccc}
 0&\to& L_b&\to&H^{(b+1)}&\to&H^{(b)}&\to&0\\
 &&\Vert&&\cup&&\cup\\
 0&\to& L_b&\to&2H^{(b+1)}&\to&2H^{(b)}&\to&0
 \end{array}
\]
induces a pairing
\begin{equation}\label{pair}
 Q_b\colon X_b\times Y_b\longrightarrow\mathbf{F}_2,\qquad \ker_L Q_b=X_{b+1}.
\end{equation}
Indeed, let $K_b$ be the kernel of $\mathcal{S}(H^{(b)})\to X_b$. Exactness in cohomology and the inverse image property identify $K_b$ with the image of $\mathcal{S}(2H^{(b)})$. Naturality identifies $K_b^\perp$ with the right radical of the pairing for the bottom row, namely $Y_b$ by \cite[Theorem 1.3]{MS}. Taking the annihilator once more gives
\[
 {}^\perp Y_b=K_b+\operatorname{im} \bigl(\mathcal{S}(H^{(b+1)})\to\mathcal{S}(H^{(b)})\bigr),
\]
since the second summand is the left radical for the top row. The image of this sum in $X_b$ is $X_{b+1}$. For $b=1$ we have $2H^{(2)}=L_1$, so $Y_1=\mathcal{S}(L_1^\vee)$. For full torsion intervals we obtain $\beta_b$ in \eqref{long}, with right radical $I_{b+1}$ on the dual. Precomposition with $u_*$ gives the cross pairing there.

\subsection{Equations with unequal elementary divisors}
Vary $b$ of the additional primes in Proposition~\ref{sampleprop}. Let $\Sigma$ consist of $S$ and the prime factors of the support that remain fixed. Prescribe the restriction of each varying character to $\Sigma$. Let $M$ be $H^{(b)}$, $M'_b$ or one of the modules from a previous stage, so that $2^bM=0$. We describe the image of Selmer cocycles under reduction modulo $2M$ by a finite system whose size may depend on $r$. The codimensions in the comparison with Selmer classes are bounded in terms of the intervals, $S$ and $B$.

Write $\chi$ for the total character. Use the map
\[
 \Phi_\chi\colon\mathcal{D}\to\mathcal{R},\qquad (C,(k_v))\longmapsto(d_\chi C,(C_v-k_v)_{v\in\Sigma}).
\]
Here $C$ is a normalized continuous one-cochain in $M$ unramified as a function off $\Sigma$, meaning that each such restriction factors through the unramified quotient. Use $k_v\in\mathcal{K}_v(M)$ at $\Sigma\setminus S$, $k_v=0$ at $S$, and all global two-cochains and local one-cochains as target.

For an abelian group $U$ put $\operatorname{gr}^i U=2^iU/2^{i+1}U$. Pointwise lifts preserving zero identify the graded pieces of the cochains with cochains in $\operatorname{gr}^i M$. At $\Sigma\setminus S$ the corresponding identification for the Kummer conditions follows from \eqref{local} and surjectivity for quotient kernels. Every sign acts trivially on $\operatorname{gr}^i M$, so the induced maps $\Phi_i=\operatorname{gr}^i \Phi_\chi$ are fixed as the primes vary. Their kernels consist of residual cocycles satisfying the stated local conditions. For the rest of the construction assume that the dimensions of these kernels and their dual analogues are $O_r(1)$. Proposition~\ref{sampleprop} gives this bound on its event, since every graded module occurs in the list, and changing local conditions at $S$ and at the $b$ varying primes changes each dimension by $O(1)$.

For an abelian group $D$ of exponent dividing $2^b$ consider the flag
\[
 B_l(D)=\ker(D/2D\xrightarrow{2^l}2^lD/2^{l+1}D),\qquad 0\le l\le b .
\]
Lift an adapted basis of $D/2D$. For a vector first entering $B_l(D)$, replace its lift $v$ by $v-2w$ with $2^lv=2^{l+1}w$. The new lift has order $2^l$. The induced map from the direct sum of these cyclic groups to $D$ is an isomorphism on every graded piece, hence an isomorphism.

In $\mathcal{D}/2\mathcal{D}$ take a basis adapted simultaneously to $B_l(\mathcal{D})$ and $\Phi_0^{-1}B_l(\mathcal{R})$, by lifting bases of the intersections modulo the sum of the two preceding intersections. Multiplication by $2^l$ identifies $U/2U$ modulo $B_l(U)$ with $\operatorname{gr}^l U$. Under these identifications $\Phi_0$ induces $\Phi_l$, so
\[
 B_l(\mathcal{D})\subseteq \Phi_0^{-1}B_l(\mathcal{R}),\qquad \Phi_0^{-1}B_l(\mathcal{R})/B_l(\mathcal{D})\simeq\ker \Phi_l .
\]
Every vector entering the two flags at different indices contributes to at least one such quotient. Their number is at most $\sum_{l<b}\dim\ker \Phi_l$. Let $T_0$ be the subgroup generated by the lifts of these vectors. The images of the remaining vectors extend to an adapted basis of the target modulo two. Lifting these bases gives
\[
 \mathcal{D}=T_0\oplus D_*,\qquad \mathcal{R}=R_*\oplus O_*,\qquad D_*\simeq R_* .
\]
The block of $\Phi_\chi$ from $D_*$ to $R_*$ differs from this isomorphism by a map into $2R_*$. Identify $D_*$ with $R_*$ and write the block as $1+E_\chi$. Since $E_\chi^b=0$, the unique input with $T_0$-coordinate $t_0$ and zero $R_*$-component of its image is
\[
 (C_\chi,k_\chi)(t_0)=t_0- \sum_{a=0}^{b-1}(-E_\chi)^a\operatorname{pr}_{R_*}\Phi_\chi(t_0).
\]

On graded piece $i$ project to the remaining coordinates all tuples $(a,(l_v))$ with $a$ a two-cocycle unramified as a function off $\Sigma$ and $dl_v=a_v$. Their span has dimension $O_r(1)$. To bound the dimension modulo the full image of $\Phi_i$, first map the tuple to $[a]$. The local primitives at $\Sigma$ and the unramified condition elsewhere place $[a]$ in the fixed kernel of localization in degree two.

For $a=dh$ complete the local tuple by unramified primitives at $v\notin\Sigma$, which exist since the unramified quotient has cohomological dimension one. The differences $l_v-h_v$ are local cocycles and are unramified almost everywhere. Modulo the local conditions and global classes, Poitou--Tate duality bounds the dimension of these differences by the dual Selmer dimension. If their image in this quotient vanishes, adding a global cocycle to $h$ gives a preimage under $\Phi_i$, up to local coboundaries at $S$ of bounded dimension. Passing from the full image of $\Phi_i$ to the image of $\operatorname{gr}^i D_*$ costs at most $\dim\operatorname{gr}^i T_0$ further dimensions.

We choose cyclic generators of $O_*$ so that the preceding subspaces are supported on $O_r(1)$ coordinates in total. For each length, project the subspaces to the coordinates of that length. Their projections span a space of dimension $O_r(1)$. Choose a basis of this span, extend it to a basis over the residue field and lift the change of basis to the cyclic summands of that length.

Let $O_0$ be the sum of the selected cyclic factors. The remaining equations are represented on these coordinates by the map
\[
 F_\chi\colon T_0\longrightarrow O_0,\qquad t_0\longmapsto\operatorname{pr}_{O_0} \Phi_\chi\bigl((C_\chi,k_\chi)(t_0)\bigr).
\]
Write $[b]=\{1,\ldots,b\}$. For $J\subseteq[b]$, fix two choices at each position in $J$ and let $\Delta_J$ be the product of the corresponding difference operators (second value minus first). Then
\begin{equation}\label{div}
 \Delta_J(C_\chi,k_\chi,F_\chi)(T_0) \subseteq 2^{|J|}(\mathcal{D}\oplus O_0).
\end{equation}
In the twisted differential a sign is a product of the signs at the varying positions. Taking a difference in $k$ positions introduces a product of $k$ even integers. In the product rule for a composite, each position contributes one difference to one factor, with the other factors evaluated at the appropriate endpoints. Thus every summand is divisible by $2^{|J|}$. Applying the rule to the finite inverse series proves \eqref{div}. In particular $\Delta_{[b]}F_\chi=0$ since $2^bO_0=0$.

Let $W_\chi$ be the reduction of $C_\chi(\ker F_\chi)$ modulo $2M$. By \eqref{div} the map $t_0\mapsto C_\chi(t_0)\bmod 2M$ is fixed. Call an input strict if it solves the original equations and the resulting cocycle vanishes at all varying primes. The strict inputs have bounded index in $\ker F_\chi$.

For $t_0\in\ker F_\chi$ the residual $\Phi_\chi((C_\chi,k_\chi)(t_0))$ has zero projections to $R_*$ and $O_0$. Its reduction modulo two belongs to the subspace detected by these projections and hence vanishes. At each varying prime $C_\chi(t_0)\bmod 2M$ is then an unramified cocycle, determined by its Frobenius value. Impose zero on these values.

If strictness holds modulo $2^iM$, the residual on $\operatorname{gr}^i M$ is again of the prescribed type by $d_\chi^2=0$. At a varying prime the previous vanishing puts the local cochain in $2^iM$, so its differential on the next graded piece factors through the unramified quotient. Again the retained projection detects the whole residual. At this stage vanishing on Frobenius imposes at most $b\dim\operatorname{gr}^i M$ binary linear conditions. After $b$ steps the index is at most $2^{b\sum_i\dim\operatorname{gr}^i M}=|M|^b$, independently of $r$.

Conversely, on Selmer cocycles, vanishing at $S$ and at the varying primes defines a subgroup of bounded index, by local finiteness and the two tame generators. Thus $W_\chi$ and the image of Selmer cocycles modulo $2M$ meet in bounded codimension in both spaces.

For a bounded number of choices with the same $F_\chi=F$, intersect the strict subgroups of $\ker F$ before reduction. This yields common strict lifts on a subspace of bounded codimension. The same comparison holds after a further projection of the coefficients. In particular, on the right of \eqref{pair} we first fix a linear section of the map from the residual image for $M'_b/2M'_b$ onto its image for $L_b^\vee$. We then restrict this single section to the common strict subspace.

\subsection{Differences of the pairings}
We extend the calculation for full torsion in \cite[\S4]{NC} to the pairing \eqref{pair}. Call a tuple of primes a vertex. At each vertex extend the pairing on the two strict subspaces to a bilinear form $Q$ on the corresponding spaces obtained from $W_\chi$ by projection. Consider a Cartesian product of two choices at each position, called a box, on which the maps $F_\chi$ for both modules are constant. Put $J=\{1,\ldots,b-1\}$. Denote the character differences at positions $i\in J$ by $\psi_i$ and at the last position by $\psi$. Assume that each $\psi_i$ is trivial at both last primes $z_0,z$.

Use common strict inputs with residual cocycles $x,y$ after projection, write $C,C'$ for the corresponding solutions, and lift $C$ pointwise to $\widehat C$ in $H^{(b+1)}$ preserving zero. For $0\le l\le b$ put $p_l(v)=2^{b-l}v$ on $2^lH^{(b+1)}$. For $0\le l<b$ put $q_l(2^lv)=v|_{L_b}$ on $2^lM'_b$. If $2^l(v-w)=0$, then $v-w$ annihilates $2^l(2H^{(b+1)})\supseteq L_b$, so $q_l$ is well defined. Both maps kill the next layer and satisfy
\[
 p_{l+1}(2v)=p_l(v),\qquad q_{l+1}(2v)=q_l(v)
\]
whenever both sides are defined. Work in $R=\mathbf{F}_2[\varepsilon_i:i\in J]/(\varepsilon_i^2:i\in J)$ and set
\[
 \begin{split}
 \mathcal{U}&=\sum_{I\subseteq J}\varepsilon_I p_{|I|}(\Delta_I\widehat C),\qquad \mathcal{V}=\sum_{I\subseteq J}\varepsilon_I q_{|I|}(\Delta_I C'),\\
 \mathcal{Z}&=\sum_{I\subseteq J}\varepsilon_I p_{|I|+1} (\Delta_{I\cup\{b\}}\widehat C),\qquad a=d_\chi\widehat C\in C^2(K,L_b).
 \end{split}
\]
where $\varepsilon_I=\prod_{i\in I}\varepsilon_i$ and each undifferenced position is held at its first choice. By \eqref{div} the differences of order $l$ take values in $2^l$ times the coefficient module. For $\widehat C$ the ambiguity in lifting lies in $2^bH^{(b+1)}$, so this remains true for $l\le b$.

In $\mathcal{U},\mathcal{V}$ each coefficient depends only on the endpoints used and on the corresponding residual input before projection. The residual input determines $t_0\bmod 2T_0$ because the equations determine the local $k_v$ modulo two. Changing the lift of $t_0$ or a choice outside $I$ changes the $I$th difference by an element of $2^{|I|+1}$ times the coefficient module, by \eqref{div}. The constant terms are $\mu_b x,y$, where $\mu_b\colon L_0\to L_b$ is multiplication by $2^b$.

Twist the residual actions over $R$ by $\prod_i(1+\varepsilon_i\psi_i)$. The product rule gives
\[
 d\mathcal{U}=d\mathcal{V}=0,\qquad d\mathcal{Z}=\psi\smile \mathcal{U}+\varepsilon_J\Delta_{[b]}a .
\]
To verify the second identity, take the coefficient of $\varepsilon_I$ and expand $\Delta_{I\cup\{b\}}(d_\chi\widehat C)$. Each difference assigned to the sign contributes twice the corresponding character difference on the graded piece. The identities for $p_l$ absorb the powers of two. Terms in which the last difference acts on $\widehat C$ give $d\mathcal{Z}$, and those in which it acts on the sign give $\psi\smile \mathcal{U}$. On the other side $p_{|I|+1}$ kills $a$ unless $I=J$, when it is the identity on $L_b$. The calculation without the last difference gives $d\mathcal{U}=d\mathcal{V}=0$ by the same rule for $p_l,q_l$.

Let $e_J$ be the coefficient of $\varepsilon_J$ in the extended evaluation pairing. It is invariant since the extra action squares to one. We choose cochains $h=h_{xy}$ bilinearly in $x,y$ such that
\[
 dh=e_J(\mathcal{U}\smile \mathcal{V}).
\]
The cup product is locally trivial in cohomology. At $\Sigma\setminus S$ each coefficient satisfies the Kummer condition by \eqref{local}. On the left, divide the difference in the Kummer group, lift to $H^{(b+1)}$ and multiply by $2^b$. On the right, use the quotient to $L_b^\vee$. Local duality gives vanishing at these places.

At $S$ and at both last primes the cocycles vanish. At an earlier endpoint $i$ both cocycles are divisible by $\varepsilon_i$, since every coefficient omitting $i$ can be evaluated with that endpoint selected. Their product vanishes because $\varepsilon_i^2=0$. At the remaining places the classes are unramified. The local-global injection for the Brauer group now gives the required primitive $h$.

Since the differential of $h$ factors through the unramified quotient off $\Sigma$, the inertia restrictions there are characters. The trivial $S$-class group provides a quadratic character with those restrictions. Subtracting it makes $h$ unramified off $\Sigma$. Choosing the primitives and corrections on basis pairs and extending bilinearly fixes $h$ on the $z_0$ slice.

The product rule and $d\mathcal{V}=0$ give
\[
 \begin{aligned}
 d\,e_J(\mathcal{Z}\smile \mathcal{V})&=\psi\smile e_J(\mathcal{U}\smile \mathcal{V}) +(\Delta_{[b]}a)\smile y,\\
 d\bigl(e_J(\mathcal{Z}\smile \mathcal{V})+\psi\smile h\bigr)&=(\Delta_{[b]}a)\smile y.
 \end{aligned}
\]
Only the constant term $y$ of $\mathcal{V}$ pairs with the top coefficient $\varepsilon_J\Delta_{[b]}a$. By reciprocity the global primitive in the mixed difference of \cite[Definition 3.2]{MS} can be replaced by the one in the second line.

At $\Sigma$ all character differences vanish. The term of $e_J(\mathcal{Z}\smile \mathcal{V})$ with index $J$ in $\mathcal{Z}$ is $(\Delta_{[b]}\widehat C)\smile y$ and cancels the global lift term. The corresponding difference of local Kummer lifts reduces to zero in $H^{(b)}$ by \eqref{div}, so lies in the $L_b$ condition. Its pairing with $y$ vanishes. For each proper $I\subset J$, the coefficients indexed by $I$ in $\mathcal{Z}$ and $J\setminus I$ in $\mathcal{V}$ satisfy the two orthogonal local conditions by \eqref{local}.

At each early endpoint $i$, both $\mathcal{Z}$ and $\mathcal{V}$ are multiples of $\varepsilon_i$ and $y$ vanishes. Away from $\Sigma$ and the endpoints the terms are unramified. At the two last primes $\mathcal{V}$ and $y$ vanish and $h$ is unramified. The character $\psi$ is ramified at each, so the local invariant of $\psi\smile h$ is the value of $h$ on Frobenius. Consequently on the common strict spaces,
\begin{equation}\label{diff}
 \Delta_{[b]}Q(x,y)=h_{xy}(\mathrm{Fr}_z)+h_{xy}(\mathrm{Fr}_{z_0}).
\end{equation}
For the cross pairing in \eqref{long}, applying $u$ to the left lifts replaces evaluation by $(v,w)\mapsto[\bar u v,w]$. Naturality of the local Kummer conditions gives the same orthogonality and hence \eqref{diff}.

\section{Counting lifts}\label{transfer}
For residual cocycles $x,y$ write $U(x),V(y)$ for their matrices of inertia values at the $r$ ordinary marks, with one row per mark. If $X$ is a space of cocycles with values in a $d$-dimensional module, put
\[
 \nu(X)=\max\{k:\text{there exist }x_1,\ldots,x_k\in X \text{ with }\operatorname{rank}(U(x_1)\ \cdots\ U(x_k))=dk\}.
\]
We say that the span of such $x_i$ has independent columns. The condition is independent of the chosen basis and passes to subspaces. Thus restriction to a subspace of codimension $c$ decreases $\nu$ by at most $c$. We use the same notation for the right variable and, when specified, for other sets of inertia rows.

\subsection{A common alternating matrix}
The translations needed for \eqref{pair} have the form
\begin{equation}\label{move}
 D(x,y)\longmapsto D(x,y)+ \operatorname{Tr}\big(V(y)^{\mathrm{t}}P U_\mu(x)\big),\qquad P\in\operatorname{Alt}_r(\mathbf{F}_2),
\end{equation}
where $U_\mu$ evaluates $\mu_b x$, the right basis is dual, and $\operatorname{Alt}$ denotes symmetric matrices with zero diagonal. For \eqref{long} use $\bar u$ in place of $\mu_b$.

\begin{lemma}\label{choose}
Fix a finite list of pairings of the form \eqref{pair} and cross pairings of the form \eqref{long}. Assign a positive integer $k$ to each requirement below, allowing repetitions. For any initial forms, a single uniform $P\in\operatorname{Alt}_r(\mathbf{F}_2)$ satisfies all the requirements simultaneously with probability at least $p_r=2^{-\binom r2}$, subject to the dimension hypothesis below.
\begin{enumerate}
\item For each designated ordinary or interval pairing, restrict on the left to a $k$-dimensional subspace with independent columns in $L_0$, making the rank at most $\dim\ker V$.
\item For each designated cross pairing, make the rank at least $k$.
\end{enumerate}
The hypothesis is that $\nu$ on each left domain in (1) and on both domains in (2) is at least a fixed multiple of one plus the sum of the requested dimensions. The multiple depends only on the list of modules and the number of requirements.
\end{lemma}
\begin{proof}
For the first requirement, restrict $D(x,-)$ to a complement of $\ker V$ and regard it as a functional on $\operatorname{im} V$. Extend the functional to the full matrix space, linearly in $x$, and represent it by $W(x)$ under the entrywise dot product. The prescription $PU_\mu(x)=W(x)$ makes the translated form vanish on the complement, so its rank is at most $\dim\ker V$.

Suppose $U_*$ is a concatenation of independent columns. The equations $PU_*=W_*$ give the prescriptions $v\mapsto v^{\mathrm{t}}W_{*,i}$ for the functionals paired with the columns $U_{*,i}$. The resulting form on the column span is alternating precisely when $U_*^{\mathrm{t}}W_*$ is alternating. Extending the columns to a basis leaves the pairings on a complement free. Thus
\[
 \exists\,P\in\operatorname{Alt}_r(\mathbf{F}_2) \text{ with } PU_*=W_* \quad\Longleftrightarrow\quad U_*^{\mathrm{t}}W_* \text{ is alternating}.
\]
Choose the next vector in an $l$-dimensional subspace with independent columns. If $a$ columns have already been prescribed and $d$ new columns are added, symmetry of the off-diagonal blocks imposes $ad$ linear equations. The new diagonal block gives $d(d+1)/2$ equations of degree at most two. Their joint indicator has degree at most $ad+d(d+1)$ and equals one at zero. The Boolean polynomial bound in the proof of Proposition~\ref{sampleprop} gives at least $2^{l-ad-d(d+1)}$ solutions.

For every nonzero combination of the $d$ new columns the resulting map is injective on this subspace, by independence of the original columns and surjectivity of $\mu_b$. At most $2^a$ vectors map into the span of the previous columns. The number of choices preserving both compatibility and independence is therefore at least
\[
 2^{l-ad-d(d+1)}-(2^d-1)2^a .
\]
The multiple in the hypothesis can be chosen so that this number is positive at every step.

For the second requirement select full columns on both sides jointly independent modulo all prescribed columns by the same counting argument. Extend the prescribed columns and these new columns to a basis. The values of the alternating form on distinct pairs of new basis vectors are free.

In each cross pairing fix an entry of $\bar u$ equal to one. For selected left and right inputs $x_i,y_j$, assign the corresponding pair of basis columns the value $\delta_{ij}+D(x_i,y_j)$ and set the other contributions to zero. Joint independence makes the assigned pairs distinct even for repeated requirements. The translated matrix on each restriction is therefore the identity.

Since $\operatorname{Alt}_r(\mathbf{F}_2)$ has order $2^{\binom r2}$, the existence of one such $P$ gives the stated probability.
\end{proof}

\subsection{The sampling argument}
Write $\Pr_X^*$ for the uniform measure on the marked sample in \eqref{mass}. At stage $b$, let $\mathcal{E}_b$ be the event that the ordinary projection bounds hold for all elementary intervals, together with the bounds already imposed on $\nu(X_j)$ for $j\le b$, on the corresponding quantities for idempotent components using all inertia rows, and on the ranks of the cross pairings for $j<b$. For an interval whose final level has been reached, retain its condition at that level. The finite maps of \S\ref{lifting} for the corresponding modules determine all these quantities up to bounded additive error. In particular the earlier cross rank is
\[
 \dim\big((u_*I_j(O)+I_{j+1}(I))/I_{j+1}(I)\big).
\]
Intersecting either space with a subspace of bounded codimension changes the displayed dimension by $O(1)$. The same bound holds for $\nu$ and the dimensions of the ordinary projection kernels and cokernels, also on idempotent components. The coboundaries have bounded dimension. Call a vertex eligible if it satisfies the bounds computed from the finite maps with this error allowance. Every vertex in $\mathcal{E}_b$ is eligible, and at an eligible vertex the original bounds hold with at most twice the allowance. Groups of choices that violate the graded dimension bounds in \S\ref{lifting} contain no vertex in $\mathcal{E}_b$.

Suppose that for each eligible vertex, whatever the initial forms, a translation as in \eqref{move} satisfies the new requirements with probability at least $p>0$. Let $\mathcal{E}_{b+1}$ impose the new requirements as well as the preceding bounds, with the indicated allowances for subspaces of bounded codimension and perturbations of bounded rank. We prove
\begin{equation}\label{transfermass}
 \liminf_{X\to\infty}\Pr_X^*(\mathcal{E}_{b+1}) \ge \frac p2\liminf_{X\to\infty}\Pr_X^*(\mathcal{E}_b).
\end{equation}
We compute both probabilities in the original marked sample, choosing the primes before testing membership in $\mathcal{E}_b$.

Fix the intervals and all data outside the $b$ varying positions. For each of the first $u=b-1$ positions, partition the candidates according to their local characters at $\Sigma$. Conditional on the resulting parts, draw $n$ candidates independently with replacement in each part and choose a uniform vertex of $[n]^u$. The selected tuple has the original distribution.

Partition the last primes according to the characters at $\Sigma$ and the quadratic residue symbols of all preceding candidates at the last prime. We call these values the label of the last prime. Each entry of the label is the value of a quadratic character over $L$. If $d_q$ generates $q$ outside $S$ and $d_z$ is the norm of the principal ray generator for the last prime, reciprocity gives $[d_z/q]=[d_q/z]$ since $d_z$ is a square at $S$.

Suppose $u>0$ and fix a label. Color each vertex by its maps $F$ and by the residue symbols corresponding to its $u$ entries. The number of colors is bounded in terms of $r$ and the fixed data. There are at most $\exp(O_r(n^{u-1}))$ possible colorings. For two last primes with the same label, \eqref{div} implies that the difference of their arrays of maps has zero $u$-fold mixed difference. The values on the coordinate faces through a fixed vertex determine the difference everywhere by inclusion--exclusion. These faces contain $O_u(n^{u-1})$ vertices, giving the stated bound.

For each coloring choose a set $D$ of size $o_r(n^u)$ such that every vertex outside $D$ lies in a monochromatic box with all its other vertices in $D$, where $n\to\infty$ for fixed $r$.

For a fixed color let $E$ consist of its vertices for which a uniform opposite vertex completes a monochromatic box with probability less than $n^{-1/4}$. Write $\rho=|E|/n^u$. Repeated Cauchy--Schwarz in the coordinates gives the first inequality, and conditioning on the first vertex gives the second in
\[
 \rho^{2^u}\le\Pr(\text{all corners lie in }E)\le n^{-1/4}.
\]
Thus $\rho\le n^{-1/(4\cdot 2^u)}$.

Include the exceptional sets for all colors in $D$. Also include the coordinate hyperplanes through $\lceil n^{1/2}\rceil$ independent uniform points. The probability that some nonexceptional vertex has no suitable opposite vertex among these points is at most $n^u e^{-n^{1/4}}$. All other vertices of the resulting box share a coordinate with the chosen opposite vertex and hence lie in $D$. The hyperplanes add $O_u(n^{u-1/2})$ vertices, proving the assertion.

For each coloring fix one such $D$ and a box for each vertex outside $D$. The coloring and the values of $Q$ on $D$ constitute a record. Each vertex carries only $O_r(1)$ entries in $\mathbf{F}_2$, so the bound on colorings and $|D|=o_r(n^u)$ give $\exp(o_r(n^u))$ possible records per label. For each record that occurs choose a last prime $z_0$ realizing it. For $\mathbf{a}\notin D$ use its box on the $z_0$ slice to construct $h$ as in \eqref{diff}, on subspaces of bounded codimension. The color fixes the maps on the box and makes the early character differences trivial at $z_0$. The label gives the same triviality at every other last prime realizing the record. Put codimension. Put
\[
 T_{\mathbf{a}}(g)(x,y)=Q_{\mathbf{a},z_0}(x,y) +h_{xy}(g)+h_{xy}(\mathrm{Fr}_{z_0}).
\]
For any last prime $z$ realizing the same record,
\begin{equation}\label{true}
 \operatorname{rank}(T_{\mathbf{a}}(\mathrm{Fr}_z)-Q_{\mathbf{a},z})=O(1)
\end{equation}
on the reference spaces. Indeed, intersect the strict subgroups over both slices before reduction. Every other vertex of the box lies in $D$, so the forms at those vertices cancel in \eqref{diff}. The two forms in \eqref{true} agree on the resulting subspaces of bounded codimension. Both last Frobenius elements act trivially and have zero cocycle values there, so the same argument applies to every conjugate over $L$.

If $b=1$ the grid consists of one vertex. The maps $F$ vanish by construction modulo two. Choose one reference per label and impose zero evaluation at its last prime.

Over $L$ take the joint image of the triples $(A,v,h)$, with $A$ the action on the modules over $R$ and $v=(\mathcal{U},\mathcal{V})$, for all basis pairs and all vertices outside $D$. It is a two-group of order bounded for fixed $r,n$, with multiplication
\[
 (A,v,h)(B,w,k)=(AB,v+Aw,h+k+e_J(v_L,(Aw)_R)).
\]
Beginning with ordinary inertia $\tau_i$, take successive commutators with the early inertias of $\mathbf{a}$, then with $\tau_j$. In the affine quotient, commuting a translation by $v$ with an element of linear part $A$ gives translation by $(A-1)v$. At an early inertia the factor $A-1$ is $\varepsilon_l$ for a box containing that candidate in position $l$, and zero otherwise. Thus after the early commutators the translation in a surviving box is $\varepsilon_J$ times the constant term of $v(\tau_i)$. Commuting with the translation at $\tau_j$ leaves only the central coordinate. The two orders of the product contribute
\[
 [\mu_b x(\tau_i),y(\tau_j)]+[\mu_b x(\tau_j),y(\tau_i)] .
\]
A nonzero contribution requires a box containing all the candidates of $\mathbf{a}$. Such a box contains $\mathbf{a}$ as a vertex, and each chosen box has just one vertex outside $D$. Hence only the box chosen for $\mathbf{a}$ contributes. For a cross pairing replace $\mu_b$ by $\bar u$. Give each unordered pair of rows at each vertex an independent uniform bit. The resulting products of commutators are uniform on the central subgroup, since the homomorphism from the space of bits is surjective. This realizes independent matrices $P$ across vertices and a common $P$ for all pairings at each vertex.

For $b\ge2$ the rows may also run through all fixed inertia generators outside $S$ and their $G$-conjugates. These generators lie in $G_L$, and the early character differences are unramified there. The calculation applies to distinct rows even above the same prime.

\subsection{Averaging at the last prime}
For $u>0$ and $\alpha>0$, let $f$ be the indicator of the event that at least $\alpha n^u$ vertices outside $D$ are eligible but the forms $T_{\mathbf{a}}$ meet the new bounds at fewer than a fraction $p/2$ of these vertices. Let $\bar f$ be its average under conjugation and $P_Z$ the averaging operator over the central subgroup generated by the preceding commutators. Independence across vertices and the binomial tail bound give $P_Z\bar f\le\exp(-p\alpha n^u/8)$ on every coset. We estimate the sum of $\bar f-P_Z\bar f$ over labels and records by applying the Frobenius estimate separately to the class function attached to each fixed record.

Put $T_X=\log X$ and let $\mathfrak{m}$ be the product of primes in $\Sigma$ outside $S$. By counting ideals divisible by each prime, $\mathbb{E}_X^*\omega(\mathfrak{m})=O_r(\log\log X)$, so we may exclude $\omega(\mathfrak{m})>(\log\log X)^2$ with probability $o_r(1)$. There are at most $2^{O_{r,n}(1+\omega(\mathfrak{m}))}$ labels. Thus the parts of relative size less than $e^{-T_X^{1/20}}$ at the first $u$ positions have total probability $o_{r,n}(1)$. Given the original sample, we can keep its prime at each position as one draw and add $n-1$ further draws. By the prime ideal theorem in the fixed ray class, each additional draw lies over a specified prime $q$ of $K$ with probability $\ll_r e^{T_X^{1/20}}\log X/\mathrm{N} q$. The probability of any repetition is consequently $o_{r,n}(1)$.

Write $\ell(z)\in\mathbf{F}_2^k$ for the label of the last prime. For a fixed label $\ell_0$,
\[
 \mathbf{1}_{\ell(z)=\ell_0} =2^{-k}\sum_{\eta\in\mathbf{F}_2^k} (-1)^{\langle\eta,\ell_0\rangle}(-1)^{\langle\eta,\ell(z)\rangle}.
\]
Each term involves one product of quadratic characters, and the sum of the absolute coefficients is one. Multiplying by the fixed ray indicator and $\bar f-P_Z\bar f$ gives an absolute coefficient sum $O_{r,n}(1)$.

Central averaging removes the constituents trivial on the subgroup generated by the displayed commutators. The label and ray characters are trivial on that subgroup. Each remaining constituent has nilpotent image of bounded order and is nontrivial on at least one of the commutators. Outside $S$ its ramification lies over the fixed support or the first $u$ sets of candidates. A nontrivial iterated commutator requires a nontrivial image of every inertia element in it. This forces ramification at both ordinary marks, or, when using all inertia rows, at an early candidate since $u\ge1$.

Let $\mathfrak{b}$ be the product of the primes of $K$ outside $S$ below this ramification. For $R_0<\mathrm{N}\mathfrak{b}\le2R_0$ we have $e^{T_X^{1/5}}/2\le R_0\le X^{O_{r,n}(1)}$, and the kernel field discriminant is at most $(2R_0)^A$ by the degree bound. Lemma~\ref{zero} with $\epsilon<1/(3A)$ leaves $O_{r,n}(R_0^{1/3})$ exceptions.

Discard a grid if the product of the fixed prime factors and the primes in the first $u$ positions of the grid is divisible by such an exceptional $\mathfrak{b}$. For a fixed product, assign its primes to the actual sample or the $u(n-1)$ extra draws, with at most $(1+\omega(\mathfrak{b}))^{u(n-1)}$ assignments. An assigned actual part $\mathfrak{b}_0$ has probability $O_r(1/\mathrm{N}\mathfrak{b}_0)$ by \eqref{mass} and bounded multiplicity. Applying the conditional bound for each extra draw, the total discarded mass is at most
\[
 \exp(O_{r,n}(T_X^{1/20}+\log\log X)) \sum_{\substack{R_0\ {\mathrm{dyadic}}\\R_0\ge e^{T_X^{1/5}}/2}} R_0^{-2/3}=o_{r,n}(1).
\]
The exceptional set is a union over the products $\mathfrak{b}$ and is determined before the last prime is chosen. Its measure thus incurs no factor from the number of labels or records.

For a surviving grid the error per label and record on the last interval $(Z,\lambda Z]$ is $O_{r,n}((Z/\log Z)e^{-c_{r,n}T_X^{1/10}})$ by Lemma~\ref{zero}. The threshold holds since $\log Z\ge T_X^{1/5}$ and the logarithm of the discriminant bound is $O_{r,n}(T_X)$. Higher residue degrees, extra ramified primes and the reference prime contribute at most $O_{r,n}(\sqrt Z+1+\omega(\mathfrak{m}))$. For fixed $r,n$ the errors summed over all labels and records are $o(Z/\log Z)$.

For each record sum $\bar f$ over all primes with its label. The central average contributes at most $\exp(-p\alpha n^u/8)$ times the label count, and the prime sum estimate bounds the difference. If fewer than the required fraction succeed for the actual record after the bounded rank adjustments, \eqref{true} gives $f=1$ for every conjugate. Summing the nonnegative functions over all records therefore bounds the failure count. There are $\exp(o_r(n^u))$ records per label and the label counts sum to the interval count. Thus the probability of failure is at most
\[
 \exp(o_r(n^u)-p\alpha n^u/8)+o_{X;r,n}(1),
\]
Let $e$ be the proportion of eligible vertices in a grid. Outside this exceptional event, choosing a uniform vertex gives success probability at least
\[
 \frac p2\left(e-\alpha-\frac{|D|}{n^u}\right).
\]
Indeed, at least $en^u-|D|$ eligible vertices lie outside $D$, and the estimate is automatic if there are fewer than $\alpha n^u$ such vertices. Since every vertex in $\mathcal{E}_b$ is eligible, $\mathbb{E} e\ge \Pr_X^*(\mathcal{E}_b)$ up to the discarded mass. Taking $X\to\infty$, then $n\to\infty$ and finally $\alpha\downarrow0$ proves \eqref{transfermass}. For $b=1$ the central average of the success indicator is at least $p$ on eligible labels, so the prime sum estimate gives \eqref{transfermass} directly.

\section{Bounding the corank and completing the proof}
Include all optimal direct sums of representatives on the rational irreducible summands of \S\ref{lattices} and their duals. Use the integral idempotents $e$ projecting onto the summands. Changing a representative by homothety preserves all the Kummer conditions by the integral Hom theorem. Write $m$ for the maximum number of optimal homothety classes on one summand.

\subsection{An upper bound using all inertia values}
For an idempotent $e$ let $\nu_e$ denote the invariant $\nu$ on $eI_j$ computed using all inertia rows outside $S$ and their conjugates. The evaluation kernels have dimension at most a fixed $C_S$, by finiteness of the groups of classes unramified outside $S$.

At a stage $b\ge2$ use all the fixed inertia rows in \eqref{move}. Write $d=\dim eA[2]$ and take dual bases on the paired components. The ordinary projection bounds imply $\dim eI_1=rd+O(1)$ and likewise on the dual. The restriction of $\beta_j$ to the components cut out by $e,e^\vee$ has left and right radicals $eI_{j+1}$ and $e^\vee I_{j+1}$ on the respective sides, by adjointness. Both dimensions therefore drop by the same rank. Passing to the common strict subspaces costs bounded codimension, so the two reference spaces $X,Y$ satisfy $\dim X-\dim Y\le H_0$ for a fixed $H_0$. All varying inertia rows vanish on these subspaces.

For a uniformly translated form $D^P$,
\[
 \mathbb{E}_P\#\{x\in\ker_L D^P:\operatorname{rank} U(x)=d\} \le 2^{H_0+C_S+d(d+1)/2}.
\]
Fix $x$ with $\operatorname{rank} U(x)=d$ and write $n$ for the number of rows. In a basis extending the columns of $U(x)$, the kernel of $P\mapsto PU(x)$ consists of alternating forms on the complementary $n-d$ coordinates. The image thus has dimension
\[
 \binom n2-\binom{n-d}2=nd-d(d+1)/2 .
\]
On the full matrix space, pairing with $V(Y)$ has rank $\dim Y-\dim\ker V$. Restricting to the image of $P\mapsto PU(x)$ lowers this rank by at most $d(d+1)/2$. Since $\dim\ker V\le C_S$, the equations $D^P(x,Y)=0$ impose at least $\dim Y-C_S-d(d+1)/2$ independent affine conditions. Consequently
\[
 \Pr_P(x\in\ker_L D^P)\le 2^{-\dim Y+C_S+d(d+1)/2}.
\]
Summing over at most $2^{\dim X}$ choices of $x$ proves the expectation bound.

A $k$-dimensional subspace with independent columns contributes $2^k-1$ to the count. For $M_*$ tests let
\[
 J_0=\max_e\{H_0+C_S+d_e(d_e+1)/2\} +\lceil\log_2(2M_*)\rceil ,
\]
where $d_e$ is the dimension for the component tested. For each test the probability of $\nu_e>J_0$ is at most $2^{H_0+C_S+d_e(d_e+1)/2}/(2^{J_0+1}-1)$ by Markov's inequality. The union bound gives probability at least $1/2$ that all the left kernels have $\nu_e\le J_0$. To transfer this bound to $eI_{b+1}$, intersect with the strict left subspace, impose the equations from the omitted right directions and intersect with the kernel of the error in \eqref{true}. Each restriction has bounded codimension. The upper bounds on $\nu_e$ therefore increase by at most a fixed constant. Taking $p=1/2$ in \eqref{transfermass} retains at least one quarter of the preceding lower probability.

\begin{lemma}\label{repeat}
Suppose the $\nu_e(eI_j)$ on this list are bounded by a fixed $J$ at $m$ consecutive levels $a-m+1,\ldots,a$, with $a-m+1\ge2$. Outside $o(X)$ twists in the chosen region, $\dim I_a$ is bounded independently of $r$.
\end{lemma}
\begin{proof}
For a component of dimension $d$ set $c_d=dJ+3d+C_S$, enlarging $C_S$ to cover the finite list of unramified spaces below. We prove $\dim eI_a\le mc_d$.

For $X_0\subset eI_j$ there is a nonzero column functional $\lambda$ with
\[
 \operatorname{rank}(x\mapsto U(x)\lambda)\le dJ+d.
\]
Suppose instead that each map has rank greater than $dJ+d$. At any stage with at most $J$ chosen vectors, the span of the chosen columns has dimension at most $dJ$. For fixed $\lambda\ne0$, fewer than a fraction $2^{-d}$ of the vectors $x\in X_0$ have $U(x)\lambda$ in that span. Taking the union over $2^d-1$ choices of $\lambda$ leaves a vector whose columns extend the independent set. Iteration gives $J+1$ vectors with independent columns, contrary to the hypothesis.

Fix $\lambda$ satisfying the bound and restrict $X_0$ to the kernel of $x\mapsto U(x)\lambda$. Let $D$ be the sum of the $D(x)$ for the remaining classes. Including all conjugate rows makes $D$ stable and places it in the proper hyperplane defined by $\lambda$. By Proposition~\ref{tail}, outside a set of $o(X)$ twists each $D(x)$ gives an optimal quotient. The lattice inequality gives optimality for their sum. If $D=0$, the inertia values of each remaining class coincide at all primes of the support. Requiring the common value to vanish imposes at most $d$ conditions, leaving a space of dimension at most $C_S$. Including the cost $dJ+d$ of killing the column map, we get $\dim X_0\le c_d$ in this case.

Otherwise write $P$ for the current lattice, put $A_{P'}=A_P/D$, and let $f\colon A_P\to A_{P'}$ be the quotient isogeny. The lattice $P'$ is optimal and differs from $P$ only on the chosen summand. Let $g\colon A_{P'}\to A_P$ satisfy $gf=[2]$. To obtain $f_*x=0$ at level one impose vanishing of the common inertia value modulo $D$, at cost at most $d$. The images are then unramified outside $S$, so taking the kernel costs at most $C_S$ further dimensions.

Let $\chi$ denote the common twist. For each remaining $x$ choose a lift $z$ to level $j$ in the component. Since $f_*z$ has zero reduction at level one, the torsion exact sequence and the inverse image property of the Kummer conditions give a class $w$ at level $j-1$ on $A_{P'}$ mapping to $f_*z$. Under inclusion at level $j$, the image of $g_*w$ is $[2]z$. Hence $g_*w$ differs from the reduction of $z$ by an element of
\[
 \ker\bigl(H^1(K,A_P^\chi[2^{j-1}])\to H^1(K,A_P^\chi[2^j])\bigr).
\]
This kernel is the image of the connecting map from $A_P^\chi(K)[2]$. Its projection to the component at level one has dimension at most $d$. Thus the image of the remaining space modulo $g_*I_{j-1}(P')$ has dimension at most $d$. Restrict to the kernel of this quotient map and choose a linear section of $g_*$ there. The codimension lost is at most
\[
 (dJ+d)+(d+C_S)+d=c_d.
\]

If $\dim eI_a>mc_d$, the case $D=0$ cannot occur during the first $m$ steps. The successive sections give a nonzero subspace at the end on which the composite back is injective. Two of the resulting $m+1$ lattices on the component are homothetic. Over the intervening $l$ steps the last lattice, before normalization, is $2^{-z}$ times the first, with $zd=\sum\dim D<ld$. The composite map back is multiplication by $2^l$ before normalization, hence by $2^{l-z}$ after identifying the homothetic lattices. Since $z<l$, the composite vanishes modulo two. This contradicts injectivity on the nonzero subspace. Summing over the components gives $\dim I_a\le\sum_e m c_{d_e}$, independently of $r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $a_{ij}$ be the multiplicity of $\mathbf{Z}/2^j\mathbf{Z}$ in $H_i$ and consider each pair with $a_{ij}>0$. Write $h$ for the integer attached to $A_i$ in \S\ref{lattices}. For $j>h$ we require the rank in \eqref{long} at $b=j-h$ to be at least $a_{ij}N$ plus a fixed constant. For $j\le h$ with nonzero second difference, \eqref{length} gives the required multiplicity outside $o(X)$ twists. For the remaining $j$ take $H=Q_j/P_j$ as in \eqref{short}. If $H$ has exponent $2^l$, it suffices that $\nu(X_l)$ exceed $a_{ij}N$ by a fixed constant. The map $L_0\to Q_j/R$ is a nonzero surjection, so evaluation on the projected inertia values is injective on any subspace with independent columns.

We induct on the level. For a $d$-column elementary module choose $\lfloor r/d\rfloor$ matrices with an identity block on disjoint sets of $d$ rows and zero elsewhere. Their span has independent columns. Intersecting with the image in Proposition~\ref{sampleprop} costs bounded codimension. Lifting a basis through evaluation gives $\nu\ge\lfloor r/d\rfloor-O(1)$.

To continue an interval, use the first part of Lemma~\ref{choose}. The right projection kernel is bounded by that for $L_b^\vee$. Intersecting the chosen space with the common strict space costs bounded codimension. Restoring the missing right directions and accounting for \eqref{true} increases the rank by a bounded amount. Formula \eqref{pair} therefore gives $\nu(X_{b+1})\ge k-O(1)$, measured throughout in the full $L_0$.

Continue ordinary inputs on both sides in the same way until their required levels. At each such level impose all the current cross ranks simultaneously by the second part of Lemma~\ref{choose}. Restriction and \eqref{true} again change the ranks by at most a constant. By \eqref{transfermass} the lower probability at each stage is at least $p_r/2$ times the preceding one, with only bounded changes to the earlier bounds.

Choose $b_*\ge1$ bounding the required step numbers, taking $b_*=1$ if there are no requirements. Use $B=b_*+m$ additional marks from the outset. At steps $b_*+1,\ldots,b_*+m$ use all fixed inertia rows. These steps start at $b\ge2$ and bound $\nu_e$ at the $m$ consecutive levels $b_*+2,\ldots,B+1$. The enlargement of $J_0$ at each transfer depends only on the fixed list and $B$.

Apply Lemma~\ref{repeat} with $a=B+1$. Kummer exactness maps $I_a(P)$ onto $2^{a-1}C_P[2^a]$, which contains $(C_P)_{\mathrm{div}}[2]$. Its dimension bounds the corank of $C_P$, an isogeny invariant. The resulting bound is independent of $r$.

By Lemma~\ref{choose}, each required dimension is at most a fixed multiple of one plus the sum of the subsequent requirements. The final requirements are $O(N+1)$ and the number of steps is fixed. Backward induction gives $r=O(N+1)$ and the lower bound for the marked probability
\[
 e^{-Cr^2}(p_r/2)^{b_*}4^{-m}\ge e^{-C_1N^2}, \qquad p_r=2^{-\binom r2}.
\]

For fixed $N$ the marking multiplicity is bounded independently of $X$, so exceptional sets of size $o(X)$ have marked measure $o(1)$. Dividing \eqref{mass} by the multiplicity bound cancels the factor $\binom{M_0}r$. The lower density of the unmarked twists is therefore at least a fixed positive constant times
\[
 e^{-Cr^2}\,2^{-b_*(\binom r2+1)}\,4^{-m} \left(\frac{\beta\alpha_\lambda}{\lambda[L:K]}\right)^{r+B+1}.
\]
Since $\log\lambda\le\lambda-1$ and $\lambda\le4/3$, the base of the last power has a fixed positive lower bound. With $r=O(N+1)$ the total loss in the logarithm is $O(N^2)$.

In each $Z_T$ choose a single elementary divisor decomposition and select $Na_{ij}$ factors of each order $2^j$. Splitting off the divisible part of the two-primary Tate--Shafarevich group realizes their sum as a direct summand. Summing over the finitely many choices of local data proves the theorem for either height.
\end{proof}

\subsection{Probabilities for repeated summands}
The estimates also identify when the quadratic exponent is necessary. For each $T,j$ use the interval defining $W_j$ and put
\[
 b_j=\max_P\mathbb{E}_{\Gamma} w_P,\qquad L_j^*=\max_{\mathbb{E}_{\Gamma} w_P=b_j}G_P .
\]
By \eqref{length} and \eqref{CLT}, jointly for every fixed finite list,
\[
 \frac{m_j(Z_T)-(2b_j-b_{j-1}-b_{j+1})t}{\sqrt t} \ \Longrightarrow\ 2L_j^*-L_{j-1}^*-L_{j+1}^* .
\]
Indeed, a lattice with mean below $b_j$ attains $W_j$ with probability tending to zero, and the maximum over the remaining lattices is a continuous function of the normalized vector.

Partition by the signs of all candidate weight differences and second differences, ordering first by mean and then by the Gaussian linear form for ties. Identically zero functions stay zero. All other boundaries have limiting probability zero by \eqref{CLT}. Let $\gamma$ be the total Gaussian probability of the regions on which $D_j$ is positive for every pair $(i,j)$ with $a_{ij}>0$. Write $E_N$ for the event that $H_i^{\oplus N}$ is a direct summand of $\operatorname{Sha}(A_i^d/K)$ for every $i$, with no restriction on coranks. This is equivalent to $m_j(Z_{T_i})\ge Na_{ij}$ for all required pairs, with $T_i=T_2A_i$. Indeed, projection to a finite direct summand kills the divisible part, and the quotient by that part splits. For each fixed $N$ we have
\[
 \gamma\le\liminf_X\Pr_X(E_N)\le\limsup_X\Pr_X(E_N) \le\gamma+C e^{-cN^2}.
\]
Indeed, on the regions contributing to $\gamma$, each required $D_j$ tends to infinity in probability. By \eqref{length} the corresponding $m_j(Z_T)$ therefore exceeds $Na_{ij}$ with probability tending to one. On every other region some required $D_j$ vanishes. The event $E_N$ then requires an error of at least $Na_{ij}\ge N$ in \eqref{length}. The upper bound follows from the tail estimate and a finite union bound.

If $\gamma=0$, Theorem~\ref{main} supplies the matching lower bound $e^{-C_1N^2}$, even with the corank restriction. Suppose $\gamma>0$. Choose a subregion of positive limiting probability on which each required $D_j$ is at least $\delta\sqrt t$ for some fixed $\delta>0$, as in \S\ref{lattices}. Apply the construction in the proof of Theorem~\ref{main} on this subregion with $N=1$. Let $\mathcal{A}$ be the resulting set of twists with bounded coranks. For each fixed $N$, \eqref{length} gives $\#\{d\in\mathcal{A}\setminus E_N:H(d)\le X\}=o(X)$, where $H$ denotes the chosen height. Hence $\mathcal{A}\cap E_N$ has the same positive lower density as $\mathcal{A}$, with the corank bound chosen at $N=1$.

\end{document}